\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{hyperref}
\hypersetup{
  hidelinks,
  pdfauthor={Zhongpai Gao},
  pdftitle={Four-ranks of class groups and the spectrum of Legendre symbols},
  pdfsubject={Quadratic class groups, Redei matrices, random matrices}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\title{Four-ranks of class groups and the spectrum of Legendre symbols}
\author{Zhongpai Gao\\\texttt{gaozhongpai@gmail.com}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
For a product of distinct primes congruent to $1$ modulo $4$, the
Legendre symbols between them determine the narrow $4$-rank of the
associated real quadratic field. How much
can we recover if we keep only the eigenvalues of the Legendre matrix?
We show that even the sum of their fourth powers often suffices.

Let $d\le X$ be squarefree with $n$ prime factors, all $1$ modulo $4$.
Prescribe the narrow $4$-rank $k$, put $N=2^{n-1-k}$ and write
$L=\log\log X$. Fix the product of the primes up to $(\log X)^{64}$
at a value at most $L^A$ for fixed $A$, and fix the number $r$ of
remaining primes with $|r-L/2|\le L^{2/3}$. Among these $d$, our rule
recovers $k$ with probability tending to one exactly when $N=o(r^2)$.
For $N\le r^{2-\delta}$ with fixed $\delta>0$, the failure probability
decays faster than every fixed inverse power of $r$.

Each prime receives one of $N$ possible binary labels. Counting
eigenvalues outside $[-1,1]$ requires every label to occur for growing
$N$ and has its transition at $r\sim N\log N$. The fourth power sum
measures how often two labels agree. At the boundary $r^2/N\to\lambda<\infty$ we compute its
success probability from a Poisson count and independent Gaussian noise.
\end{abstract}



\section{Introduction}

Suppose someone gives us the eight eigenvalues of a Legendre matrix.
Their fourth powers sum to $840$. What can we infer about the class
group of the associated real quadratic field? Our rule predicts a
narrow $4$-rank of three. We will check this prediction on an explicit
field, then ask how often the rule works.

\paragraph{From primes to a matrix.}
Let $d=p_1\cdots p_n$ be a product of distinct primes congruent to
$1$ modulo $4$. The narrow $4$-rank $k$ counts the cyclic factors of
the narrow ideal class group of $\mathbb Q(\sqrt d)$ whose orders are
divisible by four, in an invariant factor decomposition. For $i\ne j$,
put $K_{ij}=1$ if $p_i$ is a square modulo $p_j$ and $K_{ij}=-1$
otherwise. Quadratic reciprocity makes $K_d=(K_{ij})$ symmetric.
Set its diagonal to zero.

If we have the entries, we can replace $+1$ by $0$ and $-1$ by $1$,
then choose the diagonal to make each row sum zero modulo two.
The resulting binary matrix $R_d$ gives the answer by the R\'edei
rank formula \cite{FK,KP,Stevenhagen},
\[
 k=\operatorname{rk}_4\operatorname{Cl}^+(d)
   =n-1-\operatorname{rank}_{\mathbb F_2}R_d.
\]
Our question is what remains possible after we discard the entries.
Write $s=n-1-k$ and $N=2^s$. Recovering $k$ amounts to identifying
one power of two.

\paragraph{The fourth-power rule.}
Given just the eigenvalues $\lambda_1,\ldots,\lambda_n$ with $n\ge4$,
compute
\[
 \widehat p=
 \frac{\sum_i\lambda_i^4-n(n-1)(2n-3)}{n(n-1)(n-2)(n-3)} .
\]
If $\widehat p>0$, round $\log_2(1/\widehat p)$ to the nearest integer
to estimate $s$, then subtract that integer from $n-1$. Otherwise
give no estimate. For the opening example, $\widehat p=(840-728)/1680
=1/15$. Since $\log_2 15$ rounds to four, the answer is $7-4=3$.
Example~\ref{ex:trace-primes} verifies it directly.

\paragraph{Why repeated labels help.}
Lemma~\ref{lem:quotient-representation} assigns each prime a binary
vector of length $s$. There are $N$ possible vectors, which we call
labels. In a first approximation, the $n$ labels are independent and
uniform. Two of them agree with probability $1/N$. Expanding
$\operatorname{tr}(K_d^4)$ counts closed walks of length four with
a sign. The subtraction above removes walks that visit fewer than
four vertices. For a walk on four vertices, averaging over just one
label leaves an indicator that two other labels agree. This explains
why $\widehat p$ estimates $1/N$ and why a relative error smaller than
$1-1/\sqrt2$ suffices.

Compare this with counting the eigenvalues outside $[-1,1]$. Their
number $M_d$ is at most $N$ by Proposition~\ref{prop:single-matrix}.
For growing $N$, equality requires seeing every label. In the example
$N=16$ but there are only eight eigenvalues. Repeated labels can be
plentiful long before all labels appear.

\paragraph{When does the rule succeed?}
Here is an unconditional case of Theorem~\ref{thm:trace}. Write
$L=\log\log X$ and $y=(\log X)^{64}$. Among the $d\le X$ above, fix
the product $a$ of the primes at most $y$, the number $r$ of primes
above $y$, and any feasible $k$. Assume $a\le L^A$ for a fixed $A>0$
and $|r-L/2|\le L^{2/3}$. Choose uniformly from the resulting set.
Only the sampling rule uses $k$. The estimator sees the eigenvalues
alone.

\begin{itemize}
\item \emph{Fourth powers.} The chance of a correct answer tends to
one exactly when $N=o(r^2)$. At $N\asymp r^{3/2}$ the failure
probability is $O_D(r^{-D})$ for every fixed $D>0$
(Corollary~\ref{cor:trace-example} gives a concrete family).
\item \emph{Counting.} For $N\to\infty$, the chance that $M_d=N$
tends to $\exp(-e^{-c})$ when $r/N-\log N\to c$. It tends to one
or zero when the difference tends to $+\infty$ or $-\infty$,
respectively (Corollary~\ref{cor:full-count-threshold}).
\end{itemize}

These are statements about fields of a prescribed rank. If $k$ stays
bounded, $N$ grows exponentially in $n$, well beyond the range of
either rule. The fourth-power threshold concerns this particular
statistic. It does not rule out better uses of the spectrum.

\paragraph{How to read the proof.}
For recovery, read Lemma~\ref{lem:quotient-representation} and the
proof of Proposition~\ref{prop:quotient-character} for the random
labels, then Theorem~\ref{thm:small-prime-comparison} for the passage
to primes. Section~\ref{sec:trace} combines them. The key step is
\eqref{eq:trace-split}, which separates the number of equal pairs
from a remainder. At the boundary each part contributes a different
kind of fluctuation.

For two steps the separate proofs in \cite{Companion} matter.
Section~S1 controls the relative probability of each sign pattern
for the rough family. Section~S6 handles already specified rows
after the small primes have been exposed. The variance calculation
for independent labels needs neither input. Their use begins when
we impose arithmetic conditions on the model.

\paragraph{Other spectral questions.}
Section~\ref{sec:quotient-scales} studies the distribution of all the
eigenvalues and the behaviour of the largest and smallest ones.
When $r/N$ has a positive finite limit, the distribution of squared
eigenvalues is described by a free multiplicative convolution of
Poisson laws (Theorem~\ref{thm:critical-law}). Small primes can change
both extremes even when they barely affect the overall distribution
(Example~\ref{ex:core-changes-edge}). On the broader family
$\mathcal D(X)$ of Section~\ref{sec:arithmetic}, the two extreme
eigenvalues have independent Tracy--Widom limits after rescaling at
fixed $4$-rank (Corollary~\ref{cor:rank-edge-independence}).

\paragraph{Earlier work.}
Fouvry and Kl\"uners \cite{FK} and subsequent work \cite{KP,CKMP}
use the binary corank to study the $4$-rank. The comparison of Chan,
Koymans, Milovic and Pagano \cite{CKMP} gives an absolute error.
To study much rarer ranks, Sections~\ref{sec:rough-all-ranks}
and~\ref{sec:small-primes} compare the probabilities of individual
sign patterns with relative error, using the argument in
\cite{Companion}. Signed four-cycles also arise in random algebraic
graphs \cite{BB}. Here we use them to estimate the binary rank and
determine the two independent contributions to the limiting error.

Earlier work on sign matrices \cite{SXT,ST} gives semicircle and
norm bounds. The correlated-matrix results \cite{AEKS,EHR} require
hypotheses beyond our comparison. The quadratic graph model of
\cite[Remark~4.21]{BB} does not cover the case of fewer binary
coordinates than rows. The supplement proves the edge theorem of
Section~\ref{sec:edge} by Chebyshev approximation.

\section{The quotient model}
\label{sec:uniform}

We first replace the arithmetic signs by fair coin tosses and fix
the rank of the resulting binary matrix. The point of the following
construction is that an unlikely rank can be sampled directly. We
will later compare its law with the distribution for primes.

In Sections~\ref{sec:uniform} and~\ref{sec:quotient-scales} the
matrix size is $r$ and $n=r-1$ counts the rows left after removing
one row. Choose independent uniform bits $b_{ij}$ for $1\le i<j\le r$.
Reflect them across the diagonal and choose the diagonal so that
each row sums to zero over $\mathbb F_2$. Write $R$ for this binary
matrix and $K$ for the associated real matrix,
\[
 K_{ii}=0,\qquad K_{ij}=(-1)^{b_{ij}}\quad(i\ne j).
\]
We write $W_r$ for $K$ before conditioning and $\kappa(R)=\dim\ker R-1$.
Conditioning on $\kappa(R)=k$ fixes the binary rank at $s=n-k$.
The next lemma explains where the $2^s$ possible labels come from.

\begin{lemma}[Quotient representation]
\label{lem:quotient-representation}
Choose $C\in\mathbb F_2^{n\times s}$ uniformly among matrices of full
column rank, and independently choose a uniform invertible symmetric
$s\times s$ matrix $B$. If $v_1,\ldots,v_n$ are the rows of $C$ and
$v_r=\sum_{i=1}^n v_i$, then
\[
 R_{ij}=v_i^{\mathsf T}Bv_j
\]
has the uniform binary row-sum-zero law conditioned on $\kappa(R)=k$.
\end{lemma}

\begin{proof}
The principal $n\times n$ minor $S$ determines $R$ uniquely:
$R=USU^{\mathsf T}$, where $U$ has first $n$ rows $I_n$ and
last row $\mathbf1^{\mathsf T}$. In particular the two ranks
coincide. We represent $S$ as $CBC^{\mathsf T}$. Every symmetric matrix of
rank $s$ has exactly $|\mathrm{GL}_s(\mathbb F_2)|$ such
representations: the columns of $C$ form a basis of its image, and
each basis determines a unique invertible symmetric $B$. Thus the
minor is uniform in its rank stratum. The definition of $v_r$ gives
the unique row-sum-zero extension. The empty matrices give the same
statement when $s=0$.
\end{proof}

\paragraph{Occupancies and characters of the same kernel.}
Put $N=2^s$, $\lambda=r/N$, and, for $a,b\in\mathbb F_2^s$, define
\[
 U_{ab}=N^{-1/2}(-1)^{a^{\mathsf T}Bb},\quad
 Z_{ia}=\mathbf1_{\{v_i=a\}},\quad
 D=Z^{\mathsf T}Z,\quad
 \Delta_{ii}=(-1)^{v_i^{\mathsf T}Bv_i}.
\]
Character orthogonality gives the common identities
\begin{equation}
 U=U^{\mathsf T},\quad U^2=I,\quad |U_{ab}|=N^{-1/2},\qquad
 K=\sqrt N\,ZUZ^{\mathsf T}-\Delta,\quad\|\Delta\|=1.
 \label{eq:quotient-occupancy}
\end{equation}
The nonzero spectrum of $(K+\Delta)/\sqrt r$ agrees with that of
$\lambda^{-1/2}D^{1/2}UD^{1/2}$. The diagonal entries of $D$ are the
quotient occupancies; write $\ell_r=\max_aD_a$.
Their classes are intrinsic: $v_i=v_j$ if and only if
$e_i+e_j\in\ker R$, since the full quotient-row matrix has full column rank.
Moreover $K+\Delta$ has rank at most $N$ and Frobenius norm $r$.
Thus $\|K\|\ge r/\sqrt N-1$, and at most $N$ eigenvalues lie outside
$[-1,1]$, by the min--max principle. Also $\operatorname{tr}U=\sqrt N$ for alternating $B$ and zero otherwise,
since $a^{\mathsf T}Ba$ is zero or a nonzero linear form. These facts
control dense samples; the character estimate below controls sparse ones.

\subsection{Averages of products of signs}
\label{sec:quotient-comparison}

For a simple graph $F$ on the vertex set $[r]$, write $v(F)$ for the
number of its nonisolated vertices, $A_F$ for its adjacency matrix
over $\mathbb F_2$, and
\[
 \chi_F(K)=\prod_{ij\in F}K_{ij},\qquad
 \eta_{r,s}(v)=2\min\{2^{s-n},5\,2^{v-s}\}.
\]

\begin{proposition}[Comparison after fixing part of the matrix]
\label{prop:quotient-character}
Fix $A\subseteq[r]$, put $h=|A|$, $M=n-h$, and let $\mathcal C$
be any event of positive probability determined by $B$ and the labels
$(v_i)_{i\in A}$. In particular it may prescribe any feasible internal
sign pattern on $A$. For a nonempty graph $F$ outside $A$, with
$u=v(F)$ and $h+u<r$,
\begin{equation}
 \left|\mathbb E[\chi_F(K)\mid\kappa(R)=k,\mathcal C]\right|
 \le 2^{-s\operatorname{rank}(A_F)/2}
       +2\sqrt5\,2^{(u-M)/2}.
 \label{eq:partial-character-comparison}
\end{equation}
There is no factor involving $\Pr(\mathcal C\mid\kappa=k)^{-1}$.
Without the additional condition, the sharper bound is
\begin{equation}
\label{eq:quotient-character-comparison}
 \left|\mathbb E[\chi_F(K)\mid\kappa(R)=k]\right|
 \le 2^{-s\operatorname{rank}(A_F)/2}+\eta_{r,s}(v(F)),
 \qquad v(F)<r.
\end{equation}
Consequently, for a multilinear polynomial
$P=\sum_F\widehat P(F)\chi_F$ supported on at most $L<r$ vertices
in each nonconstant term,
\begin{equation}
\label{eq:quotient-polynomial-comparison}
 \left|\mathbb E[P\mid\kappa(R)=k]-\mathbb E_{\rm Wig}P\right|
 \le\{2^{-s}+\eta_{r,s}(L)\}
              \sum_{F\ne\varnothing}|\widehat P(F)|.
\end{equation}
With $\mathcal C$, the same assertion holds for terms outside $A$
and $h+L<r$, with bracket $2^{-s}+2\sqrt5\,2^{(L-M)/2}$.
\end{proposition}

\begin{proof}
Initially sample the $n$ input rows independently, and write $E$ for
full column rank. Any proper subset of the $r$ labels consists of
independent linear forms in those inputs. Rebase the inputs so that
$A\cup V(F)$ are coordinate rows; this preserves $E$ and includes
the forced final label whenever it is selected.

Fix $B$ and the labels in $A$, whose span has dimension $a$.
Their remaining $M$ independent uniform labels give full span exactly
when their projections modulo that span cover a space of dimension
$t=s-a$. A feasible exposure has $t\le M$. Its spanning probability
is $\prod_{i=0}^{t-1}(1-2^{i-M})>1/4$, and its failure probability
is less than $2^{t-M}$ (zero for $t=0$).
For $u\le t$, the selected $u$ projections are independent except
with probability less than $2^{u-t}$, or less than $4\,2^{u-t}$ after
$E$. Given independence, their laws agree by $\mathrm{GL}_t$ symmetry.
The components in the exposed span remain independent uniforms.
Thus the selected labels change in total variation by at most
\[
 \min\{2^{t-M},5\,2^{u-t}\}
 \le\sqrt5\,2^{(u-M)/2}.
\]
For $u>t$ the second bound is trivial. Averaging over the actual
posterior of the exposed labels and $B$ costs no conditioning mass.

Before spanning, the character is a quadratic phase with polar
matrix $A_F\otimes B$, of rank $s\operatorname{rank}(A_F)$.
For a quadratic form $Q$ on $\mathbb F_2^d$ with polar form $\mathcal B$,
differencing gives
\[
 \left|2^{-d}\sum_x(-1)^{Q(x)}\right|^2
 =2^{-d}\sum_{z\in\operatorname{rad}\mathcal B}(-1)^{Q(z)},
\]
which is zero or $2^{-\operatorname{rank}\mathcal B}$. This proves the first
term, uniformly in $B$. Twice the total-variation bound proves
\eqref{eq:partial-character-comparison}. For $A=\varnothing$,
$t=s$ and $M=n$ give \eqref{eq:quotient-character-comparison} before
the geometric-mean bound. Finally every nonempty $A_F$ has even rank
at least two, while its Wigner character has mean zero. Summing
coefficients proves the polynomial comparisons.
\end{proof}

\subsection{One matrix at a time}
\label{sec:single-matrix}

The identities \eqref{eq:quotient-occupancy} use no randomness. They
hold for every symmetric binary matrix $R$ with zero row sums, with
$s$ its rank: the principal minor of $R$ factors as
$CBC^{\mathsf T}$ by the counting argument in the proof of
Lemma~\ref{lem:quotient-representation}. We record their consequences
in the form used for class groups. Call two indices \emph{linked} if
$e_i+e_j\in\ker R$. This is an equivalence relation, and its classes
are the sets of rows with a common label.

\begin{proposition}[Rank and spectrum of a single matrix]
\label{prop:single-matrix}
Let $R$ be a symmetric $r\times r$ matrix over $\mathbb F_2$ with zero
row sums, let $k=\dim\ker R-1$, and let $K$ be its sign matrix. Then
\begin{enumerate}
\item at most $2^{\,r-1-k}$ eigenvalues of $K$ lie outside $[-1,1]$;
\item $\|K\|\ge r\,2^{-(r-1-k)/2}-1$, equivalently
\[
 k\le r-1-2\log_2\frac{r}{\|K\|+1};
\]
\item $\|K\|\ge\ell-1$, where $\ell$ is the size of the largest
class of linked indices.
\end{enumerate}
In particular, for $d$ squarefree with $r$ prime factors, none
congruent to $3$ modulo $4$,
\begin{equation}
 \operatorname{rk}_4\operatorname{Cl}^+(d)
 \le r-1-2\log_2\frac{r}{\|K_d\|+1}.
 \label{eq:four-rank-spectral-bound}
\end{equation}
\end{proposition}

\begin{proof}
Put $M=K+\Delta=\sqrt N\,ZUZ^{\mathsf T}$ with $N=2^{\,r-1-k}$. All
entries of $M$ are $\pm1$, so its Frobenius norm is $r$, and its rank
is at most $N$. Since $\|\Delta\|=1$, Weyl's inequality gives the
first assertion. A matrix of rank at most $N$ has operator norm at
least its Frobenius norm divided by $\sqrt N$; hence
$\|K\|\ge\|M\|-1\ge r/\sqrt N-1$. For the third, the rows in one class
have a common label $v$, so $M$ equals the constant
$(-1)^{v^{\mathsf T}Bv}$ on the corresponding principal block. The
normalized indicator vector $x$ of the class has
$|x^{\mathsf T}Mx|=\ell$. The last assertion is the second one for
$R=R_d$; see Section~\ref{sec:arithmetic} for the identification of
the corank.
\end{proof}

Equality holds in \eqref{eq:four-rank-spectral-bound} when all symbols
equal $1$: then $k=r-1$ and $K_d=J-I$. For typical $d$ the right side
is about $r-\log_2r$, far from the truth. Theorem~\ref{thm:rough-all-ranks}
shows that the bound becomes sharp, up to rounding, once
$2^{\,r-1-k}\log 2^{\,r-1-k}=o(r)$.

\section{Spectral laws}
\label{sec:quotient-scales}

The same labels answer two different questions. How are the
eigenvalues distributed as a whole? How large can the most extreme
ones be? For the first we expand traces as sums over closed walks.
For the second we track how often the most common label occurs.
We work in the model of Section~\ref{sec:uniform}, write $H=K/\sqrt r$
and set $m_p(H)=r^{-1}\operatorname{tr}H^p$. All estimates are uniform
in the invertible symmetric form $B$.

\subsection{The distribution of all eigenvalues}
\label{sec:bulk-crossover}

\begin{proposition}[Walk comparison]
\label{prop:quotient-spectral-scales}
For positive integers $p_1,\ldots,p_t$ with $J=\sum_a p_a<r$ and
$N\ge r$,
\begin{align}
 \left|\mathbb E\prod_a m_{p_a}(H)
 -\mathbb E_{\rm Wig}\prod_a m_{p_a}(W_r/\sqrt r)\right|
 &\le J^J\frac rN
 +2r^{J/2-t}\min\{2^{s-n},5\,2^{J-s}\}.
 \label{eq:quotient-scale-moments}
\end{align}
\end{proposition}

\begin{proof}
Expand the $t$ closed walks. Let $G$ be their full support and $F$
their odd-multiplicity edges. Write $v,c_G$ for the vertex and component
counts of $G$, and $v_F,e_F,c_F$ for those of $F$. The degrees of $F$
are even. Its binary incidence matrix $D_F$ has rank $v_F-c_F$ and satisfies
$A_F=D_FD_F^{\mathsf T}$. Sylvester's rank inequality gives, for
$d=\operatorname{rank}A_F$,
\begin{equation}
 2v-J-2c_G\le2v_F-e_F-2c_F\le d,\qquad
 v-J/2-t-d/2\le c_G-t.
 \label{eq:walk-rank-budget}
\end{equation}
The first inequality counts the edges needed to connect the components
of $F$ and the remaining vertices: $J\ge e_F+2(v-v_F+c_F-c_G)$.
All edges outside $F$ are used at least twice, and $c_G\le t$. If $F\ne\varnothing$, then $d\ge2$.
Before full-rank conditioning, Proposition~\ref{prop:quotient-character}
bounds each equality pattern's normalized contribution by
$r^{v-J/2-t}N^{-d/2}\le(r/N)^{d/2}\le r/N$.
There are at most $J^J$ patterns. Empty odd supports contribute one
in both ensembles and cancel. The spanning correction, charged on at
most $r^J$ labelled walks, gives the second term of
\eqref{eq:quotient-scale-moments}, including walks through $v_r$.
\end{proof}

An equality pattern of a closed walk records which of its vertices
coincide, with vertices labelled in their order of first appearance.
Consecutive vertices, including the last and first, must be distinct.
For $j\ge1$ and a pattern $w$ of length $2j$, write $v(w)$ for its vertex count
and $d(w)$ for the binary adjacency rank of its odd-multiplicity
edge graph. Define
\begin{equation}
\label{eq:bulk-crossover-moments}
 c_{2j}(\lambda)=
 \sum_{\substack{w:\,v(w)-j-1=d(w)/2}}\lambda^{d(w)/2},
 \qquad c_{2j+1}(\lambda)=0,\quad c_0(\lambda)=1.
\end{equation}
Thus $c_2=1$, $c_4=2+\lambda$ and
$c_6=5+6\lambda+\lambda^2$.

\begin{theorem}[Eigenvalue distributions at every binary rank]
\label{thm:bulk-crossover}
For each $0\le\lambda<\infty$, \eqref{eq:bulk-crossover-moments}
is the moment sequence of a unique symmetric probability measure
$\nu_\lambda$. The measure $\nu_0$ is the semicircle law on $[-2,2]$;
put $\nu_\infty=\delta_0$. This family is weakly continuous on
$[0,\infty]$. With $s=r-k-1$, $N=2^s$ and
$\mathcal L_r=r^{-1}\sum_i\delta_{\lambda_i(K)/\sqrt r}$, one has
\[
 d_{\rm BL}(\mathcal L_r,\nu_{r/N})\longrightarrow0
 \quad\text{in probability}
\]
for every corank sequence, uniformly in the invertible quotient form
$B$. If $r/N\to\lambda<\infty$, every fixed empirical moment also
converges in probability and expectation. At $r/N\to\infty$ only
weak convergence to $\delta_0$ is asserted: the second empirical
moment remains $(r-1)/r$.
\end{theorem}

\begin{proof}
If $r/N\to0$, \eqref{eq:quotient-scale-moments} tends to zero
at every fixed order: use $2^{s-n}$ for $s\le n/2$ and the local
bound otherwise. One- and two-trace moments give the semicircle
moments and vanishing variances; higher orders give uniform integrability.
If $r/N\to\infty$, \eqref{eq:quotient-occupancy} leaves at most $N$
eigenvalues outside $[-1,1]$, proving weak convergence to $\delta_0$.

Now suppose $r/N\to\lambda\in(0,\infty)$, so $s=O(\log r)$.
Use the walk notation and component-sensitive budget
\eqref{eq:walk-rank-budget}.
A one-trace even pattern survives only when $v-j-1=d/2$;
every other pattern loses at least $r^{-1/2}$. For a surviving
nonempty $F$, let $D_F$ be its incidence matrix and
$a=\operatorname{rank}D_F=v_F-c_F$. Equality gives
$d=2a-e_F$, and hence
\[
 \dim(\ker D_F\cap\operatorname{im}D_F^{\mathsf T})
 =a-d=e_F-a=\dim\ker D_F.
\]
Thus the binary cycle space is contained in its orthogonal complement.
Each cycle has even length, so $F$ is bipartite. Sum the independent
quotient vectors on one side of its bipartition first: the exact
character expectation is $N^{-d/2}$ for every invertible $B$.
This proves \eqref{eq:bulk-crossover-moments}; odd lengths have no
equality because $d$ is even. In two traces, a pattern joining their
supports has $c_G<2$ and vanishes. The surviving disjoint patterns
factor, so every fixed empirical moment has vanishing variance.
The dependent final vector is included by the proper-subset argument;
full-span conditioning adds only
$O_J(r^{J/2-t}N2^{-r})=o(1)$.

There are at most $(2j)^{2j}$ patterns and $d/2\le j-1$ in a surviving
one-trace pattern. Consequently
\[
 c_{2j}(\lambda)\le(2j)^{2j}\max(1,\lambda^{j-1}).
\]
The same rank bound at higher fixed orders bounds the corresponding
finite-sample moments on compact positive $r/N$ ranges. Tightness,
uniform integrability and Carleman's criterion give a unique limiting
probability measure and convergence of every fixed moment. Existence
for each prescribed $\lambda>0$ follows, for example, along
$r=\lfloor\lambda2^s\rfloor$. All estimates are uniform in $B$.

The moment polynomials and the locally uniform bounds prove weak
continuity at every finite positive $\lambda$. Their constant term
counts the empty-odd-support patterns with $v=j+1$, namely tree walks
traversing each edge twice. This is the Catalan number, giving
continuity at zero and the semicircle law. For $\lambda>1$, the rank
bound also gives $\nu_\lambda(\{0\})\ge1-1/\lambda$: at most $N/r$
of the finite-sample eigenvalues lie outside $[-r^{-1/2},r^{-1/2}]$.
Hence $\nu_\lambda\Rightarrow\delta_0$ as $\lambda\to\infty$.
Every sequence $r/N$ has a convergent subsequence in the compactified
half-line. The preceding limits and continuity prove the moving-target
bounded-Lipschitz assertion. At infinity there is no second-moment
convergence, as the deterministic second moment shows.
\end{proof}

\begin{corollary}[Sparse edge locations]
\label{cor:sparse-edge-locations}
If $s/(\log r\log\log r)\to\infty$, then the two extreme
eigenvalues of $K/\sqrt r$ tend in probability to $2$ and $-2$.
\end{corollary}
\begin{proof}
In \eqref{eq:quotient-scale-moments} take $J=2m$ with
$m=\lceil a\log r\rceil$. The Wigner bound
$\mathbb E\operatorname{tr}(W_r/\sqrt r)^{2m}\ll r4^m$
follows from \cite[Theorem~3]{Soshnikov} by power-mean interpolation.
The hypothesis pays $J\log J=O_a(\log r\log\log r)$ and the spanning
correction is exponentially small. Markov's inequality, with $a$
large depending on $\varepsilon>0$, gives
$\Pr(\|K\|/\sqrt r>2+\varepsilon)\to0$.
The bulk law supplies eigenvalues near both edges from inside.
\end{proof}

\subsection{The limiting distributions}
\label{sec:critical-law}

For $\lambda>0$ let $\Pi_\lambda$ be the Poisson law of mean $\lambda$.
Let $d_1,d_2$ be free self-adjoint elements of a tracial
noncommutative probability space $(\mathcal A,\tau)$ whose moments are
those of $\Pi_\lambda$ \cite[Lectures~6 and~14]{NS}. We write
\[
 m_j(\Pi_\lambda\boxtimes\Pi_\lambda)=\tau\bigl((d_1d_2)^j\bigr),
\]
the moments of the free multiplicative convolution of $\Pi_\lambda$
with itself. The theorem below shows in particular that they are the
moments of a unique probability measure on $[0,\infty)$, which we
denote by $\Pi_\lambda\boxtimes\Pi_\lambda$.

\begin{theorem}[The measures $\nu_\lambda$]
\label{thm:critical-law}
For every $\lambda>0$ and $j\ge1$,
\begin{equation}
 c_{2j}(\lambda)=\lambda^{-(j+1)}\,
   m_j(\Pi_\lambda\boxtimes\Pi_\lambda).
 \label{eq:critical-law-moments}
\end{equation}
Equivalently, if $X$ has law $\nu_\lambda$, then $\lambda X^2$ has law
\[
 \lambda^{-1}\,\Pi_\lambda\boxtimes\Pi_\lambda+(1-\lambda^{-1})\delta_0 .
\]
Moreover
\[
 (\Pi_\lambda\boxtimes\Pi_\lambda)(\{0\})=e^{-\lambda},\qquad
 \nu_\lambda(\{0\})=1-\frac{1-e^{-\lambda}}{\lambda}.
\]
\end{theorem}

For $\lambda<1$ the coefficient of $\delta_0$ is negative; the atom of
$\Pi_\lambda\boxtimes\Pi_\lambda$ compensates, since
$e^{-\lambda}\ge1-\lambda$.

\begin{proof}
Fix an invertible symmetric $B$ and the matrix $U$ of
\eqref{eq:quotient-occupancy}. For a partition $\pi$ of the cyclically
ordered positions $1,\ldots,2j$ put
\[
 T_\pi=\sum_{a}\ \prod_{i=1}^{2j}(-1)^{a_i^{\mathsf T}Ba_{i+1}},
\]
where $a=(a_1,\ldots,a_{2j})$ runs over the tuples in $\mathbb F_2^s$
that are constant on the blocks of $\pi$, and $a_{2j+1}=a_1$. The
quotient of the $2j$-cycle by $\pi$ is a closed walk on $|\pi|$
vertices, possibly with loops. Let $d(\pi)$ be the binary adjacency
rank of its odd-multiplicity edges between distinct vertices. The sum
$T_\pi$ is a quadratic character sum in $|\pi|$ variables of
$\mathbb F_2^s$ whose polar form has rank $s\,d(\pi)$; loops change the
quadratic form but not its polar form. The differencing identity in
the proof of Proposition~\ref{prop:quotient-character} gives
$|T_\pi|\le N^{|\pi|-d(\pi)/2}$.

Let $w$ be the walk obtained by deleting the $\ell$ loop steps. It has
the same vertices and the same odd edges, and length $2j-\ell$. The
budget \eqref{eq:walk-rank-budget} with one component gives
$2|\pi|-(2j-\ell)-2\le d(\pi)$, that is,
\begin{equation}
 |\pi|-1-j-\tfrac12d(\pi)\le-\tfrac12\ell .
 \label{eq:critical-budget}
\end{equation}
Call $\pi$ \emph{surviving} if it has no loop and equality holds. The
surviving partitions are exactly the equality patterns counted in
\eqref{eq:bulk-crossover-moments}, and for them the proof of
Theorem~\ref{thm:bulk-crossover} gives $T_\pi=N^{|\pi|-d(\pi)/2}$.
Every other $\pi$ has $N^{-1-j}|T_\pi|\le N^{-1/2}$; without loops the
bound is $N^{-1}$, because $d(\pi)$ is even.

\emph{A surviving partition respects parity.} Let $G$ be the support
graph of the walk and $F$ its odd edges. In the equality case every
edge outside $F$ is traversed exactly twice, and their number is
$v-v_F+c_F-1$ in the notation of \eqref{eq:walk-rank-budget}. These
edges therefore join the components of $F$ and the remaining vertices
as a tree, and add no cycle: $G$ and $F$ have the same cycle space.
The proof of Theorem~\ref{thm:bulk-crossover} shows that $F$ is
bipartite. Hence $G$ is bipartite, the walk alternates between its two
sides, and positions in one block of $\pi$ have the same parity.

\emph{Two diagonal matrices.} Let $D_1,D_2$ be independent
$N\times N$ diagonal matrices with independent $\Pi_\lambda$ entries.
All cumulants of $\Pi_\lambda$ equal $\lambda$, and joint cumulants of
entries at different sites vanish. The moment--cumulant formula gives
\[
 \frac1N\mathbb E\operatorname{tr}(D_1U)^{2j}
   =N^{-1-j}\sum_\pi\lambda^{|\pi|}T_\pi,\qquad
 \frac1N\mathbb E\operatorname{tr}(D_1UD_2U)^{j}
   =N^{-1-j}\sum_{\pi\ \mathrm{respecting\ parity}}\lambda^{|\pi|}T_\pi .
\]
By the two preceding paragraphs both converge, as $N\to\infty$, to
\[
 \sum_{\pi\ \mathrm{surviving}}\lambda^{|\pi|}
   =\lambda^{j+1}c_{2j}(\lambda),
\]
since a surviving $\pi$ has $|\pi|=j+1+d(\pi)/2$.

\emph{Freeness.} We claim that $D_1$ and $UD_2U$ are asymptotically
free in expectation. Since $U^2=I$, a polynomial in $UD_2U$ is
$Ug(D_2)U$. Let $f_1,g_1,\ldots,f_m,g_m$ be polynomials with
$\int f_i\,d\Pi_\lambda=\int g_i\,d\Pi_\lambda=0$. Then
\[
 \frac1N\mathbb E\operatorname{tr}\prod_{i=1}^m f_i(D_1)\,Ug_i(D_2)U
 =N^{-1-m}\sum_{a}\mathbb E\Bigl[\prod_if_i(D_{1,a_{2i-1}})\Bigr]
   \mathbb E\Bigl[\prod_ig_i(D_{2,a_{2i}})\Bigr]
   \prod_{i=1}^{2m}\sqrt N\,U_{a_ia_{i+1}} .
\]
The first expectation vanishes unless every site occurring among the
odd positions occurs at least twice there, and similarly for the even
positions. Such tuples have at most $m$ distinct sites, so there are
$O_m(N^m)$ of them. The expectations are bounded and
$|\sqrt N\,U_{ab}|=1$. The mean trace is therefore $O(N^{-1})$. For an odd alternating word,
cycle the two end factors together and write their product as its
centred part plus its mean. The centred part gives an even alternating
word, and the mean gives a shorter odd word. Induction starts with
one centred factor. Since $D_1$ and $UD_2U$ each have the exact mean moments of
$\Pi_\lambda$, their joint mean moments converge to those of free
elements $d_1,d_2$ with law $\Pi_\lambda$. In particular
\[
 \frac1N\mathbb E\operatorname{tr}(D_1UD_2U)^j\longrightarrow
 \tau\bigl((d_1d_2)^j\bigr)=m_j(\Pi_\lambda\boxtimes\Pi_\lambda).
\]
Comparison with the previous step proves
\eqref{eq:critical-law-moments}.

\emph{An operator model and the atom.} Realize $d_1,d_2$ as free
positive operators affiliated with a finite von Neumann algebra with
faithful normal trace $\tau$, each with distribution $\Pi_\lambda$; for
instance in the free product of two copies of
$L^\infty(\Pi_\lambda)$. They have moments of all orders, so
$A=\overline{d_2^{1/2}d_1^{1/2}}$ in the algebra of $\tau$-measurable
operators defines $T=A^*A$, with
$\tau(T^j)=\tau((d_1d_2)^j)$; the moment formula for free elements
extends from the bounded truncations $d_i\mathbf1_{\{d_i\le n\}}$ by
H\"older's inequality. The distribution $\rho$ of $T$ is therefore a
probability measure on $[0,\infty)$ with moments
$m_j(\Pi_\lambda\boxtimes\Pi_\lambda)=\lambda^{j+1}c_{2j}(\lambda)$. These
grow at most like $\lambda^{j+1}(2j)^{2j}\max(1,\lambda^{j-1})$ by the
proof of Theorem~\ref{thm:bulk-crossover}. The Stieltjes Carleman sum
$\sum_j m_j(\rho)^{-1/(2j)}$ diverges, so these moments determine $\rho$. This is the measure
$\Pi_\lambda\boxtimes\Pi_\lambda$.

Let $e_i$ be the kernel projection of $d_i$, so $\tau(e_i)=e^{-\lambda}$.
The inverse square root of $d_i$ on its support is bounded, since its
nonzero spectrum lies in $\{1,2,\ldots\}$. If $k$ is the kernel
projection of $T$, then $Ak=0$. Multiplying by that inverse for $d_2$
shows that the range of $d_1^{1/2}k$ lies in both $e_2$ and $1-e_1$. The projections $e_2$
and $1-e_1$ are free, with traces $e^{-\lambda}$ and $1-e^{-\lambda}$.
For free projections $p,q$ the element $pqp$ has an atom at $1$ of mass
$\max(0,\tau(p)+\tau(q)-1)$ \cite[Example~3.6.7]{VDN}, and the
spectral projection of $pqp$ at $1$ is the meet $p\wedge q$. Here the
two traces add up to exactly one, so the meet has trace zero and
vanishes, the trace being faithful. Hence
$d_1^{1/2}k=0$, that is $k\le e_1$. Conversely $Te_1=0$. So $k=e_1$ and
$\rho(\{0\})=e^{-\lambda}$.

\emph{The law of the square.} The measure
$\lambda^{-1}\rho+(1-\lambda^{-1})\delta_0$ has total mass one and mass
$\lambda^{-1}e^{-\lambda}+1-\lambda^{-1}\ge0$ at zero, so it is a
probability measure. Its $j$th moment is $\lambda^jc_{2j}(\lambda)$ for
$j\ge1$, which is the $j$th moment of $\lambda X^2$. Both are determined
by their moments, hence equal. Evaluating at zero gives
$\nu_\lambda(\{0\})$.
\end{proof}

\begin{remark}[Classes of linked rows]
\label{rem:linked-classes}
The atom has a direct meaning. The matrix $K+\Delta$ has rank at most
the number of distinct labels. For $r$ independent uniform labels with
$r/N\to\lambda$ this number has mean $N(1-(1-1/N)^r)$ and variance at
most its mean; the dependent last label and the spanning condition
change it by at most one and by a bounded factor in probability. Thus
the number of classes of linked rows, divided by $r$, tends in
probability to $(1-e^{-\lambda})/\lambda$. The theorem says that the rank
deficiency accounts for the whole atom, in the sense that the
proportion of eigenvalues of $K/\sqrt r$ in $[-\epsilon,\epsilon]$
beyond it tends to zero when first $r\to\infty$ and then
$\epsilon\to0$. The step proving
freeness uses only $U^2=I$ and $|U_{ab}|=N^{-1/2}$; the earlier steps
use the quadratic form $B$.
\end{remark}

\begin{proposition}[Generating function and size of the moments]
\label{prop:critical-moments}
Fix $\lambda>0$ and write $G(w)=\sum_{n\ge0}m_n(\Pi_\lambda)w^n$ for
the moment series of the Poisson law.
\begin{enumerate}
\item There is a unique formal power series $w(z)=\lambda z+\cdots$
 with
 \[
  w(z)^2\,G(w(z))=z\,\{G(w(z))-1\},
 \]
 and
 \[
  1+\sum_{j\ge1}\lambda^{j+1}c_{2j}(\lambda)\,z^j=G(w(z)) .
 \]
\item For every $j\ge1$,
 \begin{equation}
  \frac2\lambda\,m_j(\Pi_\lambda)-\lambda^{j-1}
  \ \le\ c_{2j}(\lambda)\ \le\
  \lambda^{-(j+1)}\,m_{2j}(\Pi_\lambda).
  \label{eq:critical-moment-bounds}
 \end{equation}
\item The support of $\nu_\lambda$ is unbounded.
\end{enumerate}
\end{proposition}

\begin{proof}
For a law $\mu$ with all moments and nonzero mean put
$\psi_\mu(w)=\sum_{n\ge1}m_n(\mu)w^n$, let $\chi_\mu$ be its inverse
under composition, and $S_\mu(u)=\chi_\mu(u)(1+u)/u$. For free
elements the $S$-transform of the product is the product of the
$S$-transforms, as an identity of formal power series
\cite[Lecture~18]{NS}. With $\mu=\Pi_\lambda$ and
$\rho=\Pi_\lambda\boxtimes\Pi_\lambda$ this reads
$\chi_\rho(u)=\chi_\mu(u)^2(1+u)/u$. Put $u=\psi_\rho(z)$ and
$w=\chi_\mu(u)$. Then $\psi_\mu(w)=u$ and $z=w^2(1+u)/u$, which is the
displayed equation because $1+\psi_\mu=G$. It determines the
coefficients of $w$ recursively from $w=\lambda z+\cdots$.
Theorem~\ref{thm:critical-law} converts $1+\psi_\rho(z)=G(w(z))$ into
the second display.

For the lower bound in \eqref{eq:critical-moment-bounds} return to the
proof of Theorem~\ref{thm:critical-law}. Let $\omega$ be any partition of
the $j$ odd positions, and let $\pi$ consist of the blocks of $\omega$
and the $j$ even positions as singletons. Summing over the label at an
even position between two odd positions with labels $a,a'$ gives
$\sum_c(-1)^{c^{\mathsf T}B(a+a')}=N\mathbf1_{a=a'}$, since $B$ is
invertible. Going around the cycle forces all odd labels to coincide,
so $T_\pi=N^{j+1}$ exactly, and
$N^{-1-j}\lambda^{|\pi|}T_\pi=\lambda^{j+|\omega|}$. Hence $\pi$ is
surviving. The same holds with the roles of odd and even positions
exchanged. The two families share only the partition into singletons,
whose term is $\lambda^{2j}$. Every surviving term is positive, and
$\sum_\omega\lambda^{|\omega|}=m_j(\Pi_\lambda)$. Therefore
\[
 \lambda^{j+1}c_{2j}(\lambda)\ge2\lambda^jm_j(\Pi_\lambda)-\lambda^{2j}.
\]
For the upper bound, H\"older's inequality for Schatten norms and the
Cauchy--Schwarz inequality give
\[
 \frac1N\mathbb E\operatorname{tr}(D_1UD_2U)^j
 \le\mathbb E\Bigl[\Bigl(\frac1N\operatorname{tr}D_1^{2j}\Bigr)^{1/2}
       \Bigl(\frac1N\operatorname{tr}D_2^{2j}\Bigr)^{1/2}\Bigr]
 \le m_{2j}(\Pi_\lambda),
\]
and the left side tends to $\lambda^{j+1}c_{2j}(\lambda)$.

By Jensen's inequality $m_j(\Pi_\lambda)\ge\lambda^j$, so the lower
bound gives $c_{2j}(\lambda)\ge\lambda^{-1}m_j(\Pi_\lambda)$. Since
$\Pi_\lambda$ has unbounded support, $m_j(\Pi_\lambda)^{1/j}\to\infty$,
and therefore $c_{2j}(\lambda)^{1/(2j)}\to\infty$.
\end{proof}

The factor $2$ comes from the two families of partitions in the proof.

\subsection{Large eigenvalues from repeated labels}
\label{sec:occupancy-extremes}

\begin{theorem}[Extreme eigenvalues and label counts]
\label{thm:occupancy-extremes}
\label{cor:occupancy-location-scale}
Suppose $N=2^s\to\infty$ and $\lambda_r=r/N\ge(\log N)^{-\beta}$
for fixed $0<\beta<1$. Let $b_N>\lambda_r$ be the unique solution of
\[
 b_N\log(b_N/\lambda_r)-b_N+\lambda_r=\log N.
\]
For the actual maximum occupancy $\ell_r$ of Section~\ref{sec:uniform},
\[
 \frac{\ell_r}{b_N}\longrightarrow1,\qquad
 \frac{\lambda_{\max}(K)}{\sqrt{r b_N}}\longrightarrow1,\qquad
 \frac{\lambda_{\min}(K)}{\sqrt{r b_N}}\longrightarrow-1
 \quad\text{in probability}.
\]
The conclusions are uniform in the invertible symmetric quotient form $B$.
\end{theorem}

\begin{proof}
Use the kernel $U$ of \eqref{eq:quotient-occupancy}. We first replace
the actual sample by $r$ independent uniform rows, with occupancy
matrix $D$ and $\ell=\max_aD_a$; the source corrections are paid below.
It suffices to locate the extremes of $D^{1/2}UD^{1/2}$.

We use the following consequence of Tropp's principal restriction bound
\cite[Theorem~1.1]{TroppSubmatrices}. For a Bernoulli coordinate
projector $P$ of density $p$ and $q\ge2\log N$,
\begin{equation}
 \bigl(\mathbb E\|PUP\|^q\bigr)^{1/q}
 \le C\{qN^{-1/2}+\sqrt{pq}+p\}+N^{-1/2}.
 \label{eq:occupancy-flat-restriction}
\end{equation}
Indeed the off-diagonal part of $U$ has maximum entry $N^{-1/2}$,
maximum column norm at most one and operator norm at most two.
If $p\le(\log N)^{-10}$, choosing $q=A\log N$ gives
$\|PUP\|\le C_A(\log N)^{-4}$ with failure at most $N^{-A}$.

\emph{Poisson occupancies.} For now assume
$(\log N)^{-\beta}\le\lambda_r\le(\log N)^2$ and let the $D_a$ be independent
Poisson variables of mean $\lambda=\lambda_r$. All operator events
below have failure $O(N^{-3})$; constants may depend on $\beta$ and can be fixed uniformly
on this entire range of $\lambda$.

First suppose $\lambda\le\sqrt{\log N}$. Set
$t=\lceil C_0(\lambda+\log\log N)\rceil$ with fixed $C_0$ large,
$H=\{a:D_a>t\}$, $L=H^c$. Poisson Chernoff gives
$p:=\Pr(a\in H)\le(\log N)^{-10}$. With the stated failure bound,
\begin{equation}
 \alpha:=|H|/N\le(\log N)^{-8},\qquad
 \frac{\log N}{4(1+\beta)\log\log N}\le\ell\le
       \frac{10\log N}{\log\log N},\qquad
 \|U_{HH}\|\le C(\log N)^{-4}.
 \label{eq:occupancy-small-mean-good}
\end{equation}
The cardinality bound is scalar Chernoff. For the lower load bound,
monotonicity reduces to mean $(\log N)^{-\beta}$; the probability of
one box having the displayed load is $N^{-1/4+o(1)}$. Independence
then pays the failure. The upper Poisson tail is uniform for
$\lambda\le\sqrt{\log N}$. The restriction bound is
\eqref{eq:occupancy-flat-restriction}.
Conditional on $H$, the low occupancies are independent, bounded by
$t$, with mean $\mu_t$ and variance at most $2\lambda$. By Cauchy--Schwarz,
$|\mu_t/\lambda-1|\le2\sqrt{p/\lambda}=o(1)$ uniformly.
For the variance, center first at the unconditioned mean:
$\operatorname{Var}(D_a\mid D_a\le t)
\le\lambda/\Pr(D_a\le t)$.
Put $u_a=P_HUe_a$, so $\|u_a\|^2=\alpha$ exactly. Then
\[
 Q=P_HUD_LUP_H=\sum_{a\in L}D_a u_a u_a^{\mathsf T},\qquad
 \mathbb E[Q\mid H]=\mu_t(I_H-U_{HH}^2).
\]
The centered summands have norm at most $t\alpha$ and total variance
at most $2\lambda\alpha$. Matrix Bernstein
\cite[Theorem~6.1(ii)]{TroppBernstein}, in both signs at
$\delta=\lambda/\log N$, gives the conditional failure bound
\[
 2N\exp\!\left[-\frac{\delta^2}
 {2(2\lambda\alpha+t\alpha\delta/3)}\right]
 \le2N\exp\{-c_1(\log N)^{6-\beta}\}.
\]
Here $t/\log N\to0$ uniformly on this range. Thus
$Q=\lambda(I_H+o(1))$ in operator norm.
For $C_H=D_H^{1/2}U_{HL}D_L^{1/2}$ this yields
\[
 (1-o(1))\lambda D_H\preccurlyeq C_HC_H^{\mathsf T}
 \preccurlyeq(1+o(1))\lambda D_H.
\]
The largest occupancy belongs to $H$ eventually, so
$\|C_H\|\sim\sqrt{\lambda\ell}$. The two diagonal blocks of
$D^{1/2}UD^{1/2}$ have norms at most $\ell\|U_{HH}\|$ and $t$.
Both are $o(\sqrt{\lambda\ell})$: the first costs at most
$C(\log N)^{-4+(1+\beta)/2}/\sqrt{\log\log N}$ relatively, while
\[
 \frac{t^2}{\lambda\ell}\ll_\beta
 \frac{\log\log N}{\sqrt{\log N}}+
 \frac{(\log\log N)^3}{(\log N)^{1-\beta}}\longrightarrow0.
\]
The off-diagonal block matrix has extremes $\pm\|C_H\|$, proving
both signed estimates in this range.

Now suppose $\sqrt{\log N}\le\lambda\le(\log N)^2$. Set
$\delta=(C_2\log\log N/\lambda)^{1/2}=o(1)$, and take
$H=\{a:|D_a-\lambda|>\delta\lambda\}$. Scalar Chernoff with $C_2$
large again gives $p\le(\log N)^{-10}$. Outside an event of probability
$O(N^{-3})$,
\[
 h:=|H|\le N(\log N)^{-8},\quad
 \|U_{HH}\|\le\varepsilon_N=C(\log N)^{-4},\quad
 \ell\le C_3(\lambda+\log N).
\]
Let $D_0$ agree with $D$ on $H$ and equal $\lambda I$ on $L$.
Since $D_L/\lambda=I+O(\delta)$, and $L$ is nonempty,
$\ell\ge(1-\delta)\lambda$ and
\begin{equation}
 \|D^{1/2}UD^{1/2}-D_0^{1/2}UD_0^{1/2}\|
 \le C\delta\sqrt{\lambda\ell}.
 \label{eq:occupancy-low-replacement}
\end{equation}
There is a useful exact block description of $U$. Write
$A=U_{HH}$, $S=(I-A^2)^{1/2}$ and $W=S^{-1}U_{HL}$.
Then $WW^{\mathsf T}=I_H$ and $U_{LL}W^{\mathsf T}=-W^{\mathsf T}A$.
In the orthogonal decomposition
$H\oplus\operatorname{ran}W^{\mathsf T}\oplus\ker W$,
\[
 U=\begin{pmatrix}A&S&0\\S&-A&0\\0&0&V\end{pmatrix},
 \qquad V=V^{\mathsf T},\quad V^2=I,\quad\operatorname{tr}V=\operatorname{tr}U.
\]
Replace the first two blocks by
$\left(\begin{smallmatrix}0&I\\I&0\end{smallmatrix}\right)$ to obtain
an involution $U_0$ with $\|U-U_0\|\le2\varepsilon_N$.
As $D_0=\lambda I$ on the low space, the spectrum of
$D_0^{1/2}U_0D_0^{1/2}$ consists exactly of
$\pm\sqrt{\lambda D_a}$, $a\in H$, and the spectrum of $\lambda V$.
Both signs of $V$ occur for large $N$, because
$\dim V=N-2h=N-o(N)$ and $|\operatorname{tr}V|\le\sqrt N$.
Its extremes are consequently
\[
 \pm\max\{\lambda,\sqrt{\lambda\max_{a\in H}D_a}\}
   =\pm(1+O(\delta))\sqrt{\lambda\ell}.
\]
For $H=\varnothing$ interpret the inner maximum as zero.
The remaining perturbation has norm at most
$C\varepsilon_N\ell=o(\sqrt{\lambda\ell})$, since
$\ell/\lambda\ll1+\log N/\lambda\ll\sqrt{\log N}$.
Together with \eqref{eq:occupancy-low-replacement}, Weyl proves both
extreme estimates on this second range.

The sum of the Poisson occupancies has mean $r$ and equals $r$ with
probability $\asymp r^{-1/2}\gg N^{-1/2}(\log N)^{-1}$.
Conditioning therefore preserves the preceding high-probability operator
statements and gives exactly the multinomial law of the iid row sample.

For $\lambda_r\ge(\log N)^2$, work directly with the multinomial
sample. Chernoff with
$\eta=(\log N/\lambda_r)^{1/4}=o(1)$ gives
$\max_a|D_a/\lambda_r-1|=o_{\Pr}(1)$.
Hence $D^{1/2}UD^{1/2}=\lambda_r U+o_{\Pr}(\lambda_r)$ and
$\ell\sim\lambda_r$. Since $U$ has both signs, this proves both
extreme estimates here as well. In all ranges the factor
$\lambda_r^{-1/2}$ leaves the kernel extremes equal to
$\pm(1+o_{\Pr}(1))\sqrt{r\ell}$ before normalization.

The load bounds show that the largest occupancy tends to infinity
throughout the stated range.
Deleting the sign diagonal changes the norm by at most one. Replacing
one iid row vector by the required sum changes its row and column by
operator norm at most $2\sqrt r$, and changes the largest occupancy
by at most one. These errors are $o(\sqrt{r\ell})$.
Finally full-column-rank conditioning has failure at most
$N2^{-r+1}=o(1)$, since $r\ge N/(\log N)^\beta$. All estimates are uniform in $B$.
\emph{Deterministic normalization.} First use the fixed iid row sample; its last-row correction changes the
maximum by at most one. Put $F(x)=x\log(x/\lambda_r)-x+\lambda_r$, so $F(b_N)=\log N$.
First suppose $\lambda_r\le C\log N$; then $b_N=O_C(\log N)$.
For fixed $0<\varepsilon<1$, convexity gives
\[
 F((1+\varepsilon)b_N)\ge(1+\varepsilon)\log N.
\]
Indeed $b_NF'(b_N)=b_N\log(b_N/\lambda_r)\ge F(b_N)$.
A binomial Chernoff union bound proves the upper occupancy bound.
If $(1-\varepsilon)b_N\le\lambda_r$, the lower bound follows from
$\ell_r\ge\lambda_r$ for a fixed sample. Otherwise write
$(1-\varepsilon)b_N=(1-a)\lambda_r+ab_N$, where $a\le1-\varepsilon$.
Convexity now gives $F((1-\varepsilon)b_N)\le(1-\varepsilon)\log N$.
For $u=\lfloor(1-\varepsilon)b_N\rfloor$, Stirling's formula gives
$N\Pr(D_1=u)\ge N^{\varepsilon+o(1)}$. Moreover, exactly,
\[
 \frac{\Pr(D_1=u,D_2=u)}{\Pr(D_1=u)^2}
 =\frac{(r-u)!^2}{r!(r-2u)!}
  \frac{(1-2/N)^{r-2u}}{(1-1/N)^{2r-2u}}=1+o(1).
\]
The error is $O_C((\log N)^{2+\beta}/N)$ uniformly here.
The second moment of the number of boxes of occupancy $u$ therefore
proves the lower bound.

When $\lambda_r/\log N\to\infty$, Chernoff gives
$\max_a|D_a/\lambda_r-1|\to0$ in probability, whereas the defining
equation implies $b_N/\lambda_r\to1$. These two alternatives cover
every subsequence. Changing the last row and conditioning on full
span have the negligible costs already proved.
\end{proof}

In particular, if $\lambda_r/\log N\to\gamma\in(0,\infty)$, then
$b_N/\lambda_r\to u_\gamma>1$, where
$u_\gamma\log u_\gamma-u_\gamma+1=1/\gamma$.
If $\lambda_r/\log N\to\infty$, then $b_N/\lambda_r\to1$.
For $\lambda_r$ bounded above and away from zero, $b_N\sim\log N/\log\log N$.
If $\lambda_r\sim C(\log N)^{-\alpha}$ with $C>0$ and
$0<\alpha<1$, then $b_N\sim\log N/((1+\alpha)\log\log N)$
(apply the theorem with any $\beta>\alpha$).
The special cases follow directly from the defining equation.

\begin{corollary}[Nearly equal label counts]
\label{thm:small-quotient}
If $N(s+1)=o(r)$, precisely $N$ eigenvalues of $K$ lie outside
$[-1,1]$ with probability tending to one. Uniformly over their indices,
they are $(1+o_{\Pr}(1))r/\sqrt N$ or $-(1+o_{\Pr}(1))r/\sqrt N$,
with respective multiplicities
\[
 (m_+,m_-)=
 \begin{cases}
 ((N+\sqrt N)/2,(N-\sqrt N)/2),&B\text{ alternating},\\
 (N/2,N/2),&B\text{ nonalternating}.
 \end{cases}
\]
This includes bounded $N$ and $s=0$; the other $r-N$ eigenvalues stay
in $[-1,1]$.
\end{corollary}
\begin{proof}
The first $n=r-1$ rows are iid before full-span conditioning, whose
cost is at most four; the last row adds one occupancy. Thus Chernoff gives
\[
 \Pr\!\left(\max_a|D_a-r/N|>un/N+1\right)
 \le8N e^{-u^2n/(3N)}\qquad(0<u<1).
\]
With $u=(N(s+1)/r)^{1/4}$ this implies $D=(r/N)(I+o_{\Pr}(1))$,
including positive occupancies. The shared kernel identity yields
$\sqrt N D^{1/2}UD^{1/2}=(r/\sqrt N)U+o_{\Pr}(r/\sqrt N)$.
Since $U^2=I$, its trace gives the stated multiplicities. Weyl pays
$\|\Delta\|=1$; as $r/\sqrt N\to\infty$, all $N$ nonzero eigenvalues
stay outside $[-1,1]$, and the deterministic rank bound excludes any others.
\end{proof}

\subsection{Fluctuations of the large eigenvalues}
\label{sec:outlier-fluctuations}

Corollary~\ref{thm:small-quotient} locates the $N$ eigenvalues outside
$[-1,1]$ when $N(s+1)=o(r)$. We now describe their deviation from
$\pm r/\sqrt N$. Let $P_\pm=(I\pm U)/2$ be the spectral projections of
$U$, with ranges $V_\pm$ of dimensions $m_\pm$. Write
$D=(r/N)(I+E)$, so that $E$ is diagonal with entries
$E_a=(D_a-r/N)/(r/N)$ and trace zero.

\begin{theorem}[Bounded number of labels]
\label{thm:outlier-fluctuations}
Fix $s\ge0$, $N=2^s$ and a nondegenerate symmetric form $B$. Let $g$ be a
centred Gaussian vector in $\mathbb R^N$ with covariance $I-N^{-1}J$,
where $J$ is the all-ones matrix. Let
$\theta_1\ge\cdots\ge\theta_{m_+}$ be the eigenvalues of
$P_+\operatorname{diag}(g)P_+$ on $V_+$ and
$\eta_1\ge\cdots\ge\eta_{m_-}$ those of
$P_-\operatorname{diag}(g)P_-$ on $V_-$. As $r\to\infty$, the
eigenvalues $\xi_1\ge\cdots\ge\xi_{m_+}$ of $K$ above $1$ and
$\zeta_1\le\cdots\le\zeta_{m_-}$ below $-1$ satisfy
\[
 \Bigl(\frac{\xi_i-r/\sqrt N}{\sqrt r}\Bigr)_{i\le m_+},\
 \Bigl(\frac{\zeta_i+r/\sqrt N}{\sqrt r}\Bigr)_{i\le m_-}
 \ \Longrightarrow\ (\theta_i)_{i\le m_+},\ (-\eta_i)_{i\le m_-}
\]
jointly in distribution. For $N=1$ the limit of the positive shift is zero. For $N=2$ the limit of
$(\lambda_{\max}(K)-r/\sqrt2)/\sqrt r$ is Gaussian with mean zero and
variance $1/4$. For $m_+\ge2$ the limit of the largest eigenvalue is
the largest eigenvalue of an $m_+\times m_+$ Gaussian symmetric matrix
and is not Gaussian in general.
\end{theorem}

\begin{proof}
For $N=1$ one has $K=J-I$ and the claimed shift tends to zero.
For fixed $N\ge2$ the first $r-1$ labels span $\mathbb F_2^s$ with
probability tending to one, and the last label changes one occupancy
by one. The multinomial central limit theorem gives
$E=\sqrt{N/r}\,\operatorname{diag}(g_r)$ with $g_r\Rightarrow g$. By
\eqref{eq:quotient-occupancy} the nonzero eigenvalues of $K+\Delta$
are those of $\sqrt N\,D^{1/2}UD^{1/2}=(r/\sqrt N)A$, where
\[
 A=(I+E)^{1/2}U(I+E)^{1/2}=U+H,\qquad
 H=\tfrac12(EU+UE)+O(\|E\|^2).
\]
The eigenvalues of $U$ are $\pm1$. For $\|H\|<1/2$, the Schur
complement with respect to $V_+\oplus V_-$ shows that the $m_+$
largest eigenvalues of $A$ differ from those of $I+P_+HP_+$ on $V_+$
by $O(\|H\|^2)$, and similarly at $-1$. Since $UP_\pm=\pm P_\pm$,
\[
 P_+HP_+=P_+EP_++O(\|E\|^2),\qquad
 P_-HP_-=-P_-EP_-+O(\|E\|^2).
\]
Multiplying by $r/\sqrt N$, the first-order terms are $\sqrt r$ times
the eigenvalues of $P_\pm\operatorname{diag}(g_r)P_\pm$, and the
remainder is $O_{\Pr}(\sqrt N)$. Weyl's inequality for $\Delta$ costs
at most one. Divide by $\sqrt r$ and use continuity of eigenvalues.

For $N=2$ the only form is $B=(1)$. Then $V_+$ is spanned by
$(\cos\frac\pi8,\sin\frac\pi8)$ and $g=(g_0,-g_0)$ with
$\operatorname{Var}g_0=1/2$, so
$\theta_1=g_0\cos\frac\pi4$ has variance $1/4$.
\end{proof}

\begin{proposition}[Growing number of labels]
\label{prop:outlier-shift}
Suppose $N\to\infty$ and $N(s+1)=o(r)$. With probability tending to
one,
\[
 \bigl(\tfrac12-o(1)\bigr)\sqrt{2r\log N}
 \ \le\ \lambda_{\max}(K)-\frac r{\sqrt N}\ \le\
 \bigl(1+o(1)\bigr)\sqrt{2r\log N},
\]
and the same holds for $-\lambda_{\min}(K)-r/\sqrt N$. The bounds are
uniform in $B$.
\end{proposition}

\begin{proof}
The Chernoff bound in the proof of Corollary~\ref{thm:small-quotient}
reads $\Pr(\max_a|D_a-r/N|>un/N+1)\le8Ne^{-u^2n/(3N)}$ for $0<u<1$.
Take $u=C\sqrt{N(s+1)/r}$ with $C^2>3\log2$. The right side is then at
most $8\cdot2^se^{-C^2(s+1)n/(3r)}$, which tends to zero because
$N\to\infty$. Hence $\|E\|=O_{\Pr}(\sqrt{N(s+1)/r})=o_{\Pr}(1)$.
The occupancies of the first $r-1$ labels are binomial before the
spanning condition, which costs $o(1)$. Their mean is
$(r-1)/N=r/N+O(1)$, so we write $\mu=r/N$ for the deviation estimate. For a deviation $u=(1\pm\epsilon)\sqrt{2\mu\log N}$
the binomial upper-tail logarithm is $-(1+o(1))u^2/(2\mu)$.
The upper bound is Chernoff's inequality. For the lower bound tilt
the binomial to mean $\mu+u+3\sqrt{\mu}$ and retain the interval of
radius $2\sqrt{\mu}$ about that mean. Its tilted probability is
bounded below, and undoing the tilt adds $O(u/\sqrt{\mu}+1)$ to
the logarithmic cost. The quadratic expansion of binomial relative
entropy applies since $u=o(\mu)$ and $N\to\infty$.
For the upper threshold apply a union bound. For the lower
threshold the expected number of exceedances tends to infinity
and its variance is at most its mean. Indeed, conditioning on one
occupancy, the other has a binomial law with a number of trials
decreasing in the conditioned value. The last label changes the
maximum occupancy by at most one. Hence
$\max_aE_a=(1+o_{\Pr}(1))\sqrt{2N\log N/r}$.

As in the previous proof, $\lambda_{\max}(A)\le1+\lambda_{\max}(P_+EP_+)
+O(\|E\|^2)$, and a compression of $E$ has largest eigenvalue at most
$\max_aE_a$. For the lower bound let $a$ maximize $E_a$ and take
$x=P_+e_a/\|P_+e_a\|$. Then $x^{\mathsf T}Ax=1+x^{\mathsf T}Ex
+O(\|E\|^2)$. Here $\|P_+e_a\|^2=(1+U_{aa})/2$,
$(P_+)_{ac}^2=1/(4N)$ for $c\ne a$, and $\sum_cE_c=0$, so
\[
 x^{\mathsf T}Ex=\frac{(P_+)_{aa}^2E_a-E_a/(4N)}{(1+U_{aa})/2}
   =\bigl(\tfrac12+O(N^{-1/2})\bigr)E_a .
\]
Multiply by $r/\sqrt N$. The second-order term is
$O_{\Pr}(\sqrt N(s+1))$, which is $o(\sqrt{r\log N})$, and $\Delta$
costs at most one.

At $-1$ the same site is used. Since
$P_-HP_-=-P_-EP_-+O(\|E\|^2)$, one has
$\lambda_{\min}(A)\ge-1-\lambda_{\max}(P_-EP_-)-O(\|E\|^2)
\ge-1-\max_aE_a-O(\|E\|^2)$. For the other direction take
$x=P_-e_a/\|P_-e_a\|$ with the same maximizing $a$. Now
$\|P_-e_a\|^2=(1-U_{aa})/2$ and $(P_-)_{ac}^2=1/(4N)$ for $c\ne a$, so
again $x^{\mathsf T}Ex=(\frac12+O(N^{-1/2}))E_a$ and
$x^{\mathsf T}Ax=-1-x^{\mathsf T}Ex+O(\|E\|^2)$. Both extremes are thus
governed by the most occupied label, as in
Theorem~\ref{thm:occupancy-extremes}.
\end{proof}

The proposition leaves a factor two. Treating $P_+$ as a free
projection of trace one half suggests that the lower constant is the
true one; we do not prove this.

\subsection{Gaussian edge laws for observed blocks}
\label{sec:compression}
\label{sec:edge}

The GOE edge process describes the limiting eigenvalues near one end
of the spectrum of a real symmetric Gaussian matrix. Its largest point
has law $\mathrm{TW}_1$. Put $\mathfrak c(m)=m^{1/3}(\log m)^{3/2}$.

\begin{theorem}[Joint limits for observed blocks]
\label{thm:fixed-edge}
Let $K$ have the law conditioned on binary rank $s=r-k-1$.
Fix a deterministic set $A\subseteq[r]$ and any positive-probability
event $\mathcal C$ determined by $B$ and the labels in $A$; arbitrary
feasible conditions on the internal signs of $A$ are allowed.
For fixed $b$, take deterministic sets
$I_1,\ldots,I_b\subseteq[r]\setminus A$ with
$|I_i\cap I_j|\le1$ for $i\ne j$. Put $m_j=|I_j|$ and assume
$m_j\to\infty$ and $\sum_j\mathfrak c(m_j)=o(s)$.
Conditional on $\mathcal C$, the $2b$ processes
\[
 \Xi_j^\pm=\sum_{\xi\in\operatorname{Spec}K_{I_j,I_j}}
       \delta_{m_j^{1/6}(\pm\xi-2\sqrt{m_j})}
\]
converge jointly to independent GOE edge processes, and their largest
points to independent $\mathrm{TW}_1$ variables. The conclusions are
uniform over feasible $\mathcal C$, however small its probability,
and over the invertible quotient form $B$. Block sizes need not be
comparable. Without the additional condition, the limits hold jointly
with the global approximations in Theorems~\ref{thm:bulk-crossover}
and~\ref{thm:occupancy-extremes} whenever their hypotheses apply.
\end{theorem}

The proof in \hyperref[sec:revised-edge-proof]{[7, Section~S5]} compares Chebyshev
approximations to high trace powers using
Proposition~\ref{prop:quotient-character}.

\section{Quadratic fields}
\label{sec:arithmetic}

We now return to primes. This section allows a broader family of
radicands, including even ones. An estimate with a small absolute
error suffices for a fixed $4$-rank, since that rank occurs with
positive limiting probability. For the rarer ranks in the recovery
problem we will need a more precise comparison in
Sections~\ref{sec:rough-all-ranks} and~\ref{sec:small-primes}.

Let
\[
\mathcal D(X)=\{1<d\le X:d\text{ is squarefree and }
 p\mid d\Rightarrow p\not\equiv3\pmod4\}.
\]
Use uniform measure on $\mathcal D(X)$ and on each stated conditioning
event. ``Arithmetic probability'' refers to these spaces as $X\to\infty$.
Set $K_1=0$; bounded sizes do not affect any limit.

Write $\operatorname{Cl}^+(d)$ for the narrow ideal class group of
$\mathbb Q(\sqrt d)$. The class group records which ideals fail to
have a single generator; its narrow version also keeps track of signs.
Its $4$-rank counts the cyclic factors whose orders are divisible by $4$. For $d\in\mathcal D(X)$ write its prime factors as
$p_1<\cdots<p_{r(d)}$, including $p_1=2$ when $d$ is even.  Define
\[
 K_d(i,i)=0,\qquad
 K_d(i,j)=K_d(j,i)=\left(\frac{p_i}{p_j}\right)\quad(i<j).
\]
The denominator is always odd; if $p_i\ne2$, then both primes are
$1\pmod4$, so this symmetric convention agrees with quadratic reciprocity.
Its mod-$2$ R\'edei lift $R_d=(c_{ij})$ is characterized by
\[
 (-1)^{c_{ij}}=K_d(i,j)\quad(i\ne j),
\]
with diagonal chosen so that $R_d\mathbf1=0$.
Deleting the first row and column of $R_d$ gives the Legendre matrix of
\cite[Section~5]{CKMP}: its diagonal entry in column $j$ encodes the product of
the symbols $(p_i/p_j)$ over $i\ne j$, including $i=1$.  Conversely, that
principal minor uniquely determines the full symmetric row-sum-zero matrix.
Thus CKMP's matrix model and the full Laplacian convention used here are
canonically bijective, also when $p_1=2$.

Put $\mathcal S_r(X)=\{d\in\mathcal D(X):r(d)=r\}$.

\subsection{Conditioning a comparison}
\label{sec:normalized-comparison}

The arithmetic examples provide different estimates for their error.
We compare them using only the events being studied, such as events
unchanged by relabelling rows. Total variation is the largest difference
in probability assigned to the same event. The following rule controls
what happens after restricting to a smaller family.

\begin{proposition}[Normalized comparison]
\label{prop:normalized-comparison}
Let $S,T$ be finite positive measures on the observable sigma-algebra,
and put $p=T(\Omega)>0$, $q=S(\Omega)$, and
$b=|S-T|(\Omega)$, the total absolute error before normalization. If $b<p$, then $q>0$ and
\[
 |q-p|\le b,\qquad
 d_{\rm TV}(S/q,T/p)\le b/p.
\]
In particular, for probability laws $P,Q$ and a measurable weight
$0\le h\le1$, use $S=hP$, $T=hQ$ and
$b(h)=\int h\,|dP-dQ|$, with $p=Qh$. The following are sufficient
error estimates. Here, for $f=dP/dQ$, define
$D_{\chi^2}(P\Vert Q)=\int(f-1)^2\,dQ$.
\[
 \begin{array}{c|c|c}
 \text{input}&b(h)\text{ bound}&\text{sufficient condition}\\ \hline
 d_{\rm TV}(P,Q)\le\epsilon&2\epsilon&\epsilon=o(p)\rule{0pt}{2.4ex}\\
 D_{\chi^2}(P\Vert Q)\le D&\sqrt{pD}&D=o(p)\\
 |dP/dQ-1|\le\epsilon&\epsilon p&\epsilon=o(1).
 \end{array}
\]
All statements hold after restriction to the sigma-algebra of the
observables actually being transferred.
\end{proposition}

\begin{proof}
The mass bound is immediate. Since $q\ge p-b>0$,
\[
 \left|\frac pqS-T\right|(\Omega)
 \le |S-T|(\Omega)+|p-q|\le2b.
\]
Division by $2p$ proves the assertion. For the three budgets use,
respectively, the variation norm, Cauchy--Schwarz in the form
$\int h|f-1|\,dQ\le\sqrt{Qh\int h(f-1)^2dQ}$, and the pointwise
density bound. Thus every application uses its true normalizing mass,
and a small conditioning event is charged only to the extent required
by the available error.
\end{proof}

Measurable observation maps cannot increase total variation. Thus the
same budget applies to a spectral measure, a collection of blocks or
a graph-zeta statistic, once the corresponding reference law is known.
The analytic input remains family-specific: CKMP supplies the absolute
error below, while the companion proves a relative-pattern
estimate on the uniformly relabelled rough-prime family.

\subsection{Residue symbols on boxes}
\label{sec:boxwise}

All CKMP numbering refers to the published version \cite{CKMP}. We
first check its pattern estimate for the full matrix, including the
dyadic row; the ensuing averaging must retain an absolute error.

\begin{lemma}[Pattern comparison]
\label{lem:ckmp-applicability}
\label{lem:boxwise-transfer}
In \cite[Theorem~5.9]{CKMP}, replace the printed hypotheses
$k_2>D_1$ and $\log t_{k_1}<t_1^{c_2}$ by
$D_1<s_{k_0+1}$ and $\log t_{k_1}<t_{k_0+1}^{c_2}$.
The first $k_0$ coordinates may be singleton primes not $3\bmod4$,
including $2$, with Kronecker symbols at denominator $2$.
For fixed positive $\delta_1<c_7-c_8$ and
$2\delta_2<\tfrac14-c_2c_3-3c_4-c_5$, the normalized full-pattern
$L^1$ error is $O(k_2^{-\delta_1}+t_{k_0+1}^{-\delta_2})$, once
$D_1$ and $k_2$ are sufficiently large independently.

On every acceptable arithmetic box $B$, these parameters can be chosen
with $k_2=\lfloor r/4\rfloor$ and
$D_1=\exp((\tfrac12\log\log X)^{c_9})$. Consequently every
simultaneous-permutation-invariant event $\mathcal A_r$ satisfies
\[
 \left|\Pr_{d\in B}(K_d\in\mathcal A_r)
          -\Pr(W_r\in\mathcal A_r)\right|
 \le\varepsilon_B,
 \qquad \varepsilon_B\ll k_2^{-\delta_1}
                         +t_{k_0+1}^{-\delta_2}.
\]
The same bound holds for invariant observables of modulus at most one.
\end{lemma}

\begin{proof}
On pp.~27--28 of \cite{CKMP}, the normalized variance and small-fibre
terms are at most
\[
 k_1\left\{(2^{|P|+k_0+1}/k_2)^{1/2}+k_2^{-c_7}\right\}
 \ll k_2^{-(c_7-c_8)},
\]
using $k_1<k_2^{c_8}$ and $2^{|P|+k_0}<k_2^{1-2c_7}$.
This combinatorial calculation permits the fixed prime $2$. Moving
the singleton primes into $\widetilde P$, each surviving fibre has
size at least
\[
 2^{-|\widetilde P|}k_2^{-c_7}|X_i|
 \ge2^{-k_0}e^it_i(\log t_i)^{-c_3}
 \ge e^{i-k_0}t_i(\log t_i)^{-c_3}.
\]
Reindexing by $i'=i-k_0$ gives Proposition~5.7's density condition;
its other hypotheses become the stated first endpoint and upper
cutoff, $|\widetilde P|\le\log t_i-i'$, and spacing indices
$j_i-k_0$. Definition~5.3 allows $2\in\widetilde P$, while all
remaining coordinates are odd. The allowed prime products, hence the
Siegel-less condition, are unchanged. Proposition~5.7 bounds the last
term by $O(t_{k_0+1}^{-\delta_2})$; no step compares $k_2$ with $D_1$.

For completeness, the acceptable boxes meet these hypotheses as follows.
Put $\mu=\tfrac12\log\log X$ and take
$k_1=\lfloor(c_2/4)\log D_1\rfloor$. Choose
$c_9<c_8<c_7<1/2$ with $2c_9\log2<1-2c_7$, then
$c_3>5+c_7/c_9$, $c_2>0$ small,
$c_1=c_2/4$, $c_4=c_2/10$, $c_5=c_2$, $c_6>3$, and
$c_{10}>0$ sufficiently small. Thus
$c_2c_3+3c_4+c_5<1/4$. The full singleton cutoff of Definition~5.12
has $D_1<s_{k_0+1}$ and
$k_0\le2c_9\log\mu+O(1)$. Regularity gives
$\log t_{k_1},\log t_{k_1+1}=D_1^{c_2/2+o(1)}$ and
$\log t_{k_0+1}=\mu^{O(1)}$, proving both cutoff separations.
For $\ell_i=\log\log t_i$ it gives
$\ell_i\ge\max(c_9\log\mu,i)$ below $r/3$ and
$\ell_i\ge r/2$ above it. Combined with the interval prime number
theorem,
\[
 |X_i|\gg\frac{t_i e^{k_0-i}}{\log D_1\log t_i},
 \qquad
 (\log t_i)^{c_3-1}\gg e^{2i-k_0}\mu^{c_7+c_9},
\]
this proves the density bound. For
$j_i=1+i+\lfloor c_5\log t_i\rfloor$,
$j_{k_0+1}>k_1$; if $j_i\le r$, then $\ell_i=O(\log\mu)$,
$j_i\gg\log\mu$, and regularity or monotonicity gives
$\ell_{j_i}>c_6\ell_i$, as required for spacing.

Apply the pattern estimate with all pairs
$\mathcal M=\{(i,j):i<j\}$ and no auxiliary constraints. It gives
\[
 \sum_{a:\mathcal M\to\{\pm1\}}
 \left|2^{-|\mathcal M|}-\frac1{k_2!|B|}
   \sum_{\sigma\in\mathcal P(k_2)}|B(\sigma,a)|\right|
 \le\varepsilon_B.
\]
Summing over the event gives the claimed comparison: permutation
invariance makes its count independent of $\sigma$. The same
$L^1$ inequality applies to bounded invariant observables.
\end{proof}

\begin{remark}[The dyadic row]
\label{rem:dyadic-row}
For odd $p\equiv1\bmod4$, $(p/2)=(2/p)$. Thus the dyadic row can be
permuted, and the principal-minor bijection above gives the full
row-sum-zero model also for even $d$.
\end{remark}

\subsection{Arithmetic averaging and rank selection}
\label{sec:ckmp-details}

\begin{proposition}[Assembly with a varying density]
\label{prop:moving-density}
Let $r$ lie in the window of \cite[Equation~(4.3)]{CKMP}, and let
$W$ be its good set from the proof of Theorem~5.16; spacing,
regularity and the Siegel-less condition make every box meeting $W$
acceptable. Suppose
$V_r(N)\subseteq\mathcal S_r(N)$ and $0\le\delta_r\le1$ satisfy,
on every box meeting $W$,
\begin{equation}\label{eq:moving-box}
 \bigl||V_r(N)\cap\mathcal B|-\delta_r|\mathcal B|\bigr|
 \le\epsilon_N|\mathcal B|.
\end{equation}
Writing $\Phi_r(N)=|\mathcal S_r(N)|$, one has uniformly in $\delta_r$
\[
 \bigl||V_r(N)|-\delta_r\Phi_r(N)\bigr|
 \le\epsilon_N\Phi_r(N)+|\mathcal S_r(N)\setminus W|
 +\Phi_r(N)-\Phi_r\bigl(N(1-C/\log D_1)\bigr).
\]
\end{proposition}

\begin{proof}
Partition $\mathcal S_r(N)$ into $S_k$ according to the number of
prime factors below $D_1$; put $V_k=V_r(N)\cap S_k$, $\Phi_k=|S_k|$.
On CKMP's parameter set $T_k$ take
$d\nu_k=dp_1\cdots dp_k\,\allowbreak ds_{k+1}\cdots ds_r/(s_{k+1}\cdots s_r)$,
where $dp_i$ counts the allowed primes, including unit mass at $2$,
and $ds_i$ is Lebesgue measure.
Set
\[
 I_k(Y)=\int_{T_k}|Y\cap\mathcal B(\mathbf t)|\,d\nu_k,
 \qquad
 \omega_{r,k}=\prod_{i=k+1}^r
 \log\left(1+\frac1{e^{i-k}\log D_1}\right).
\]
Each integer has incidence weight at most $\omega_{r,k}$, with
equality on $G_k=W\cap S_k\cap\{\text{(5.5) holds}\}$
\cite[p.~31]{CKMP}. For $E_k=|S_k\setminus G_k|$,
\begin{equation}\label{eq:incidence-weight}
 0\le\omega_{r,k}|Y|-I_k(Y)\le\omega_{r,k}E_k
 \quad(Y\subseteq S_k),
\end{equation}
and the boundary estimate following (5.5) gives
\begin{equation}\label{eq:box-exception-mass}
 \sum_kE_k\le|\mathcal S_r(N)\setminus W|
 +\Phi_r(N)-\Phi_r\bigl(N(1-C/\log D_1)\bigr).
\end{equation}
Integration of \eqref{eq:moving-box} yields
\begin{equation}\label{eq:integrated-box-error}
 |I_k(V_k)-\delta_r I_k(S_k)|
 \le\epsilon_N I_k(S_k)\le\epsilon_N\omega_{r,k}\Phi_k.
\end{equation}
For $\omega=\omega_{r,k}$ the deficits
$a_k=\omega|V_k|-I_k(V_k)$ and $b_k=\omega\Phi_k-I_k(S_k)$ satisfy
$0\le a_k\le b_k\le\omega E_k$. Hence
$|a_k-\delta_rb_k|\le\max(\delta_r,1-\delta_r)\omega E_k$, so
\begin{equation}\label{eq:moving-density-global-error}
 \bigl||V_k|-\delta_r\Phi_k\bigr|
 \le\epsilon_N\Phi_k+\max(\delta_r,1-\delta_r)E_k.
\end{equation}
Sum over $k$ and use \eqref{eq:box-exception-mass}.
\end{proof}

Put $T_X=\log\log X$, $\Phi(X)=|\mathcal D(X)|$,
$w_{X,r}=|\mathcal S_r(X)|/\Phi(X)$, and
$\mathcal R_X=\{r:|r-T_X/2|<(T_X/2)^{2/3}\}$.
Let $\mu_X$ be the arithmetic law of $(r(d),K_d)$ and let
$\nu_X=\sum_{r\ge1}w_{X,r}\mathcal L(r,W_r)$, using the zero-matrix
convention at size one. Write $\|\mu-\nu\|_{\rm inv}$ for the
supremum event discrepancy over simultaneous-permutation-invariant
sections at each size.

\begin{proposition}[Quantitative comparison]
\label{prop:mixture-transfer}
For absolute $C,\rho>0$,
\begin{equation}\label{eq:quantitative-event-transfer}
 \|\mu_X-\nu_X\|_{\rm inv}\le CT_X^{-\rho}.
\end{equation}
The invariant events may depend on both $X$ and $r$.
\end{proposition}

\begin{proof}
CKMP's Theorems~4.1, 5.14 and the above parameters give uniform
box error $O(T_X^{-\rho_0})$ and discarded counts $G_r$ with
$\sum_{r\in\mathcal R_X}G_r\ll\Phi(X)T_X^{-\rho_0}$, for some
$\rho_0>0$. These estimates concern full sign patterns and hence
are independent of the chosen event. Apply the two preceding results
with $\delta_r=\Pr(W_r\in\mathcal A_{r,X})$. The discrepancy in size
$r$ is at most
$O(T_X^{-\rho_0}\Phi_r(X)+G_r+B_r)$, where
$B_r=\Phi_r(X)-\Phi_r(X(1-C_1/\log D_1))$.
The endpoint estimate on p.~32 gives
$\sum_rB_r\ll\Phi(X)/\log D_1$, and Equation~(4.2) gives
$\eta_X:=\sum_{r\notin\mathcal R_X}w_{X,r}
\ll e^{-cT_X^{1/3}}$. Sum these bounds and take
$\rho\le\min(\rho_0,c_9)$. No division by $\Phi_r(X)$ is used.
\end{proof}

\begin{lemma}[Symmetric-corank probabilities]
\label{lem:moving-corank-mass}
For a uniform symmetric binary $n\times n$ matrix, its corank
probabilities satisfy, uniformly for $0\le k\le n$,
$a_-2^{-k(k+1)/2}\le p_{n,k}\le a_+2^{-k(k+1)/2}$ for absolute
$a_\pm>0$. In particular $\Pr(\kappa\ge K)\ll2^{-K(K+1)/2}$,
and each fixed $k$ has a positive limiting probability.
\end{lemma}

\begin{proof}
Counting radicals and invertible quotients gives, for $m=n-k$,
\[
 p_{n,k}=2^{-k(k+1)/2}
 \prod_{j=1}^{\lceil m/2\rceil}(1-2^{1-2j})
 \frac{\prod_{j=m+1}^n(1-2^{-j})}
      {\prod_{j=1}^k(1-2^{-j})}
\]
\cite[proof of Theorem~5.16]{CKMP}. Empty products equal one;
the corresponding infinite products are positive. The bounds, tail
sum and fixed-$k$ limits follow.
\end{proof}

\begin{corollary}[Event transfer]
\label{thm:global-transfer}
\label{cor:fixed-corank-transfer}
If invariant events $\mathcal A_r$ have Wigner probabilities tending
to $L$, their arithmetic probabilities tend to $L$; the same holds
for uniformly bounded invariant observables. For fixed $k$, the
corresponding conditional assertion holds whenever the Wigner limit
given $\kappa(R)=k$ exists, with arithmetic conditioning
$\operatorname{rk}_4\operatorname{Cl}^+(d)=k$.
\end{corollary}

\begin{proof}
Apply the comparison with $r\asymp T_X$ off mass $\eta_X=o(1)$.
Level sets give bounded observables; fixed-corank conditioning divides
by a positive limiting mass, using
$\operatorname{rk}_4\operatorname{Cl}^+(d)=\kappa(R_d)$ also for
even $d$ \cite[proof of Theorem~5.16]{CKMP}.
\end{proof}

\begin{theorem}[Rank-weighted arithmetic universality]
\label{thm:weighted-rank-transfer}
For arbitrary $h_X(r,k)\in[0,1]$, set
\[
 p_X=\sum_{r\ge1}w_{X,r}\sum_{k=0}^{r-1}h_X(r,k)p_{r-1,k}.
\]
If $T_X^\rho p_X\to\infty$, the probability law on $\mathcal D(X)$
proportional to $h_X(r(d),\operatorname{rk}_4\operatorname{Cl}^+(d))$
has the joint independent GOE edge-process and independent
$\mathrm{TW}_1$ extreme-value limits of Theorem~\ref{thm:fixed-edge},
with its $r^{1/6}$ scaling and centering at $2\sqrt r$.
For any bounded continuous test $F$ of either pair and
$|a_X(r,k)|\le1$,
\[
 \mathbb E_h[a_XF]-\mathbb E_h[a_X]\mathbb E F_\infty\longrightarrow0.
\]
\end{theorem}

\begin{proof}
Put $h=h_X(r,\kappa(R))$ and $\epsilon_X=CT_X^{-\rho}$.
Layer cake gives $|\mu_X(h)-p_X|\le\epsilon_X$.
Proposition~\ref{prop:normalized-comparison}, on the invariant algebra,
therefore makes the true normalizer positive and gives
\begin{equation}\label{eq:conditional-mixture-error}
 \|\mu_X^h-\nu_X^h\|_{\rm inv}
 \le\frac{2\epsilon_X}{p_X}=o(1).
\end{equation}
Choose $K_X=\lceil\sqrt{2(\rho+2)\log T_X/\log2}\rceil$.
The previous lemma bounds the $\nu_X^h$-mass of
$r\notin\mathcal R_X$ or $k>K_X$ by
\[
 O\left(\frac{e^{-cT_X^{1/3}}+T_X^{-\rho-2}}{p_X}\right)=o(1).
\]
For the remaining indices $r\asymp T_X$ and
$k=O(\sqrt{\log T_X})$, Theorem~\ref{thm:fixed-edge} is uniform:
a violating subsequence would satisfy its quotient-growth hypothesis.
Average with the exact posterior weights
$w_{X,r}h_X(r,k)p_{r-1,k}/p_X$, then apply
\eqref{eq:conditional-mixture-error} and the R\'edei identity.
The argument remains valid after multiplication by bounded $a_X$,
giving the asserted decorrelation.
\end{proof}

\begin{corollary}[Arithmetic spectral laws]
\label{cor:unconditioned-laws}
\label{cor:fixed4}
\label{cor:moving-corank-transfer}
Unconditionally, $K_d/\sqrt{r(d)}$ has limiting semicircle measure
and norm tending to $2$ in arithmetic probability, and its two edge
processes and extremes have the independent GOE and
$\mathrm{TW}_1$ limits above. The edge conclusions also hold after
conditioning on
$\operatorname{rk}_4\operatorname{Cl}^+(d)=k_X(r(d))$ for any
nonnegative integer profile with
\[
 \max_{r\in\mathcal R_X}k_X(r)(k_X(r)+1)
 \le c_0\log\log\log X,
\]
where $c_0>0$ is absolute. This includes every fixed $4$-rank.
\end{corollary}

\begin{proof}
For the unconditioned empirical measure and norm, apply event
transfer to the Wigner laws \cite{BY}; take $h_X\equiv1$ for the
edges. Choose $c_0<2\rho/\log2$ and
$\alpha=c_0\log2/2<\rho$. The corank-mass bound gives
$p_X\gg(1-\eta_X)T_X^{-\alpha}$ for
$h_X(r,k)=\mathbf1_{\{k=k_X(r)\}}$. The weighted theorem applies.
\end{proof}

\begin{corollary}[The edge is independent of a bounded $4$-rank]
\label{cor:rank-edge-independence}
Let $\alpha_k=\lim_np_{n,k}$ be the limiting corank probabilities of
Lemma~\ref{lem:moving-corank-mass}, and let $F_1$ be the distribution
function of $\mathrm{TW}_1$. For every fixed $k\ge0$ and real $t,t'$,
the proportion of $d\in\mathcal D(X)$ with
\[
 \operatorname{rk}_4\operatorname{Cl}^+(d)=k,\qquad
 \frac{\lambda_{\max}(K_d)-2\sqrt r}{r^{-1/6}}\le t,\qquad
 \frac{-\lambda_{\min}(K_d)-2\sqrt r}{r^{-1/6}}\le t',
 \qquad r=r(d),
\]
tends to $\alpha_kF_1(t)F_1(t')$ as $X\to\infty$. In particular, among
the discriminants whose largest Legendre eigenvalue lies in a fixed
Tracy--Widom window of positive limiting probability, the $4$-rank has
the same limiting distribution as in $\mathcal D(X)$.
\end{corollary}

\begin{proof}
The event $\operatorname{rk}_4\operatorname{Cl}^+(d)=k$ has limiting
density $\alpha_k>0$ by Corollary~\ref{cor:fixed-corank-transfer} and
Lemma~\ref{lem:moving-corank-mass}. Conditionally on it,
Corollary~\ref{cor:moving-corank-transfer} with the constant profile
$k_X\equiv k$ gives independent $\mathrm{TW}_1$ limits for the two
normalized extremes. Multiply. The last assertion is Bayes' rule.
\end{proof}

\section{Rough discriminants at every 4-rank}
\label{sec:rough-all-ranks}

Suppose an event has probability smaller than the error in
\eqref{eq:quantitative-event-transfer}. Dividing by its probability
would lose all precision. We instead compare each sign pattern with
its own predicted probability. Summing such estimates over the
patterns of a given rank gives the same relative precision, however
rare the rank. We start with radicands whose prime factors all exceed
a cutoff $y$.

Put $L=\log\log X$ and $e=\binom r2$. Fix $0<c<C$ and take
an integer $cL\le r\le CL$. This includes $|r-L/2|\le L^{2/3}$.
Set $Y_r=31L+12r\log2$. For fixed $B>1$ assume
\begin{equation}
 \log y\le L^B,\qquad\frac{\log y-Y_r}{\log L}\longrightarrow\infty .
 \label{eq:rough-cutoff}
\end{equation}
Let $\mathcal D^{\rm rough}(X;y)$ be the set of squarefree $d\le X$ with
exactly $r$ prime factors, all exceeding $y$ and congruent to $1$
modulo $4$, and let $a_X$ be its cardinality. In the typical window,
$y=(\log X)^{64}$ is admissible. Let $\widetilde\mu_{X,y}$ be the
law of $K_d$ on this family after independently permuting the prime
labels uniformly, and let $U_r$ be the law of $W_r$.

\begin{theorem}[Relative pattern comparison {\hyperref[thm:rough-law]{[7, Theorem~S1.1]}}]
\label{thm:relative-pattern}
Under \eqref{eq:rough-cutoff}, uniformly in the indicated range of $r$,
\[
 \epsilon_{X,y}:=\max_\tau\bigl|2^e\,\widetilde\mu_{X,y}(\tau)-1\bigr|
 \longrightarrow0,
\]
the maximum being over all symmetric sign patterns $\tau$ with zero
diagonal. Consequently, for every event $C$ with $p=U_r(C)>0$,
\[
 \widetilde\mu_{X,y}(C)=p\{1+O(\epsilon_{X,y})\},\qquad
 d_{\rm TV}\bigl(\widetilde\mu_{X,y}(\cdot\mid C),U_r(\cdot\mid C)\bigr)
 \le\frac{\epsilon_{X,y}}{1-\epsilon_{X,y}},
\]
uniformly in $C$, however small $p$ is.
\end{theorem}

The proof in \cite{Companion} expands the indicator of a pattern into
products of Legendre symbols over independent prime variables, bounds
them with the bilinear estimate of Friedlander and Iwaniec \cite{FI},
and removes the cutoff $d\le X$ and repeated primes without a factor
equal to the number of patterns. The consequence for events is
Proposition~\ref{prop:normalized-comparison} with a pointwise density
bound. To see why this survives rare conditioning, write
$d\widetilde\mu_{X,y}/dU_r=1+e_\tau$ and
$\bar e_C=\mathbb E_{U_r}(e_\tau\mid C)$. The conditional
density minus one is $(e_\tau-\bar e_C)/(1+\bar e_C)$.
Half its mean absolute value is at most
$\epsilon_{X,y}/(1-\epsilon_{X,y})$, independently of $p$.

For $N=2^s$ and $\lambda_r=r/N$ let $b_N>\lambda_r$ be the solution of
$b_N\log(b_N/\lambda_r)-b_N+\lambda_r=\log N$, as in
Theorem~\ref{thm:occupancy-extremes}.

\begin{theorem}[The Legendre spectrum at every $4$-rank]
\label{thm:rough-all-ranks}
Assume \eqref{eq:rough-cutoff}. Let $k=k_X$ be integers with
$0\le k_X\le r-1$, put $s=r-1-k_X$ and $N=2^s$, and let $d$ be uniform
among the elements of $\mathcal D^{\rm rough}(X;y)$ with
$\operatorname{rk}_4\operatorname{Cl}^+(d)=k_X$.
\begin{enumerate}
\item The number of such $d$ is $a_X\,p_{r-1,k_X}\{1+o(1)\}$, where
 $p_{r-1,k}\asymp2^{-k(k+1)/2}$ is the corank probability of
 Lemma~\ref{lem:moving-corank-mass}. It tends to infinity.
\item With $\mathcal L_d=r^{-1}\sum_i\delta_{\lambda_i(K_d)/\sqrt r}$,
 one has $d_{\rm BL}(\mathcal L_d,\nu_{r/N})\to0$ in probability.
\item If $s/\{r^{1/3}(\log r)^{3/2}\}\to\infty$, the two point
 processes $\sum_i\delta_{r^{1/6}(\pm\lambda_i(K_d)-2\sqrt r)}$
 converge jointly to independent GOE edge processes. In particular
 $r^{1/6}(\lambda_{\max}(K_d)-2\sqrt r)$ and
 $r^{1/6}(-\lambda_{\min}(K_d)-2\sqrt r)$ converge to independent
 $\mathrm{TW}_1$ variables.
\item If $s/(\log r\log\log r)\to\infty$, then
 $\lambda_{\max}(K_d)/\sqrt r\to2$ and $\lambda_{\min}(K_d)/\sqrt r\to-2$
 in probability.
\item If $N\to\infty$ and $r/N\ge(\log N)^{-\beta}$ for a fixed
 $0<\beta<1$, then
 \[
  \frac{\lambda_{\max}(K_d)}{\sqrt{rb_N}}\longrightarrow1,\qquad
  \frac{\lambda_{\min}(K_d)}{\sqrt{rb_N}}\longrightarrow-1
  \quad\text{in probability.}
 \]
\item If $N(s+1)=o(r)$, with $N$ bounded or not, then with probability
 tending to one exactly $N$ eigenvalues of $K_d$ lie outside $[-1,1]$,
 each of them is $\pm(1+o(1))\,r/\sqrt N$, and
 \[
  \operatorname{rk}_4\operatorname{Cl}^+(d)
  =r-1-\log_2\#\{i:|\lambda_i(K_d)|>1\}
  =r-1-\operatorname{round}\Bigl(2\log_2\frac{r}{\lambda_{\max}(K_d)}\Bigr).
 \]
\item If $N=1$, the normalized shift of the largest eigenvalue tends
to zero. If $N\ge2$ is fixed,
$(\lambda_{\max}(K_d)-r/\sqrt N)/\sqrt r$ converges
 in distribution to the mixture, over a uniform invertible symmetric
 $B$, of the laws of $\theta_1$ in
 Theorem~\ref{thm:outlier-fluctuations}. If $N\to\infty$ and
 $N(s+1)=o(r)$, then $\lambda_{\max}(K_d)-r/\sqrt N$ lies between
 $(\frac12-o(1))\sqrt{2r\log N}$ and $(1+o(1))\sqrt{2r\log N}$ with
 probability tending to one.
\end{enumerate}
\end{theorem}

\begin{proof}
For these discriminants $\operatorname{rk}_4\operatorname{Cl}^+(d)$ is
the excess corank $\kappa$ of the binary Laplacian of $K_d$, as in
Section~\ref{sec:arithmetic}. The event $C=\{\kappa=k_X\}$ is invariant
under simultaneous permutation of rows and columns, and
$U_r(C)=p_{r-1,k_X}>0$. Theorem~\ref{thm:relative-pattern} gives the
count in the first assertion. It tends to infinity because
$a_X\ge X\exp\{-O_{B,c,C}(L)\}$ by the population estimate
in \hyperref[sec:supp-norm]{[7, Section~S3]}, while
$p_{r-1,k}\gg2^{-r^2}=\exp\{-O(L^2)\}$.

The same theorem bounds the total variation distance between the
conditional law of the relabelled $K_d$ and $U_r(\cdot\mid\kappa=k_X)$
by $o(1)$. The latter is the law of the sign matrix of a uniform
symmetric binary matrix with zero row sums and corank $k_X$, the model
of Section~\ref{sec:uniform}. The spectrum does not depend on the
labelling. Each remaining assertion says either that a
permutation-invariant event has probability tending to one or that a
function of the spectrum converges in distribution. Both kinds of
statement survive an error $o(1)$ in total variation, so it suffices
to quote the model. The second assertion is
Theorem~\ref{thm:bulk-crossover}, which holds for every corank
sequence. The third is Theorem~\ref{thm:fixed-edge} with
$A=\varnothing$, $b=1$ and $I_1=[r]$. The fourth and fifth are
Corollary~\ref{cor:sparse-edge-locations} and
Theorem~\ref{thm:occupancy-extremes}. The last one is
Theorem~\ref{thm:outlier-fluctuations}, averaged over the uniform form
$B$ of Lemma~\ref{lem:quotient-representation}, and
Proposition~\ref{prop:outlier-shift}.

For the sixth, Corollary~\ref{thm:small-quotient} gives exactly $N$
eigenvalues outside $[-1,1]$, all equal to $\pm(1+o(1))\,r/\sqrt N$,
and at least one of them is positive since $m_+\ge1$. Hence
$\log_2\#\{i:|\lambda_i(K_d)|>1\}=s$ and
$2\log_2(r/\lambda_{\max}(K_d))=s+o(1)$.
\end{proof}

\begin{remark}[Intermediate ranks]
\label{rem:three-ranges}
When $s=\log_2r+O(1)$, the two extremes have magnitude of order
$\sqrt{r\log r/\log\log r}$. The sparse edge location is known
throughout the range in item 4. Its fluctuation law remains open
where that range extends beyond item 3.
\end{remark}

\section{Prescribed small prime factors}
\label{sec:small-primes}

Theorem~\ref{thm:rough-all-ranks} treats prime factors above $y$.
When the small-prime product $a$ is prescribed, only symbols involving
at least one large prime can vary. For the symbols between the two sets,
we need prime counts in short intervals in progressions modulo divisors
of $4a$. We use Siegel--Walfisz if $a\le(\log\log X)^A$, and the real
Dirichlet critical-line input below for larger $a$.

\noindent\textbf{Hypothesis $\mathrm{GRH}_2$.} \emph{For every real
primitive Dirichlet character $\chi$, the function $L(s,\chi)$ has no
zero with real part larger than $1/2$.}

\medskip
Under $\mathrm{GRH}_2$, for a real nonprincipal character $\chi$
modulo $q$ and $z\ge2$,
\begin{equation}
 \sum_{p\le z}\chi(p)\ll\sqrt z\,\log^2(qz).
 \label{eq:grh-prime-sum}
\end{equation}
This follows from the explicit formula for the primitive inducing
character \cite[Theorem~5.15]{IK}, removing prime powers by partial
summation. At most $\omega(q)$ primes are omitted for the imprimitive
character. The real primitive case is covered by Alp\"oge's Dirichlet
critical-line theorem \cite{Alpoge,Sutherland}.

\subsection{The comparison}

Keep $L=\log\log X$, $cL\le r\le CL$, $e=\binom r2$ and the cutoff
\eqref{eq:rough-cutoff}. In particular $r$ can lie in the typical window
$|r-L/2|\le L^{2/3}$. Fix $J\ge1$ and let $h=h(X)$ be
integers with $2^h\le L^J$. Let $\mathcal D^{\rm sm}(X;y,h)$ be the set
of squarefree $d\le X$, all of whose prime factors are congruent to
$1$ modulo $4$, with exactly $r$ prime factors exceeding $y$ and at
most $h$ prime factors not exceeding $y$. Write $d=ab$, where $a=a(d)$
is the product of the prime factors not exceeding $y$, and put
$g=\omega(a)$. Order the prime factors of $a$ by size and label those
of $b$ by an independent uniform permutation. Then
\[
 K_d=\begin{pmatrix}K_a&C_d\\ C_d^{\mathsf T}&K_b\end{pmatrix},
\]
where $K_a$ is determined by $a$, the $g\times r$ matrix $C_d$ holds
the symbols between small and large prime factors, and $K_b$ is the
Legendre matrix of the large ones. We fix the small-prime product
$a$ when making the relative comparison.

\begin{theorem}[Relative comparison with small prime factors]
\label{thm:small-prime-comparison}
Assume \eqref{eq:rough-cutoff} and let $a$ be squarefree with at
most $h$ prime factors, all at most $y$ and congruent to $1$ modulo $4$.
Either assume $\mathrm{GRH}_2$ or restrict to $a\le L^A$ for any fixed
$A>0$. There is $\epsilon^{\rm sm}_X\to0$ such that for $d$ uniform in
$\mathcal D^{\rm sm}(X;y,h)$ conditioned on $a(d)=a$,
\[
 \max_{\sigma,\tau}\Bigl|2^{\,gr+e}\Pr\bigl(C_d=\sigma,\ K_b=\tau
   \mid a(d)=a\bigr)-1\Bigr|\le\epsilon^{\rm sm}_X .
\]
The maximum is over all $\sigma\in\{\pm1\}^{g\times r}$ and all
symmetric sign patterns $\tau$ of size $r$ with zero diagonal. The
error is uniform in $a$ and $r$ in the stated ranges.
\end{theorem}

\begin{proof}
Put $Y=X/a$ and let $\lambda=1+r^{-\ell}$ with $\ell$ fixed and large.
Use the prime cells $(z,\lambda z]$ with $z=y\lambda^j$, $j\ge0$.
Let $\mu_i$ be uniform on the primes $1$ modulo $4$ in the $i$th
cell of a product box. Its population $P_i$ is
$\gg_\ell z/(r^\ell\log z)$ by the fixed-progression prime number theorem.
Write $P_{\min}$ for the least population. All cells used below have
upper endpoint at most $\lambda Y$, and $\log\log Y=L+o(1)$.

For a nonempty set $S$ of prime factors of $a$ put
$\chi_S=\prod_{q\in S}(\cdot/q)$. The restriction to primes $1$
modulo $4$ introduces the two nonprincipal characters
$\chi_S$ and $\chi_4\chi_S$, of moduli dividing $4a$.
If $a\le L^A$, these moduli are at most $(\log z)^{A+1}$ for large $X$.
By Siegel--Walfisz \cite[Chapter~5]{IK}, subtracting the sums at
the cell endpoints gives
$|\mathbb E_{\mu_i}\chi_S|\ll_{A,M,\ell} r^\ell(\log y)^{-M}$
for every fixed $M$. Under $\mathrm{GRH}_2$, the bound
\eqref{eq:grh-prime-sum} gives
$|\mathbb E_{\mu_i}\chi_S|\ll_\ell r^\ell y^{-1/2}(\log X)^3$.
Denote the appropriate bound by $\vartheta$.
For the prescribed column $\sigma_i$ set
\[
 W_i(p)=\prod_{q\mid a}\bigl(1+\sigma_{qi}(p/q)\bigr),
 \qquad 1+\delta_i=\mathbb E_{\mu_i}W_i.
\]
Expansion gives $|\delta_i|\le2^g\vartheta$. The law
$\nu_i=W_i\mu_i/(1+\delta_i)$ is uniform on the primes satisfying the
column and has population at least $2^{-g-1}P_i$.

This separates the two uses of the small primes. Their product
bounds the character moduli in the preceding step. Their number
controls the loss in the next one. Indeed each restricted measure
has density at most $2^g/(1-2^g\vartheta)$ relative to its original
cell, and a bilinear sum has two such measures.

The Friedlander--Iwaniec estimate allows bounded coefficients
\cite[Lemma~2]{FI}. Restricting the cell measures from $\mu_i$ to
$\nu_i$ increases the $L^\infty\to L^1$ bound by at most
$4^g/(1-2^g\vartheta)^2$. The $L^1\to L^\infty$ bound is still one.
Interpolation and the replacement of the Jacobi diagonal by a
sign, as in \hyperref[sec:supp-norm]{[7, Section~S3]}, give the operator bound
\[
 \eta'\ll_\ell 2^g\bigl(r^\ell y^{-1/12}(\log X)^{19/12}
                     +P_{\min}^{-1}\bigr).
\]
For $Z_\tau=\prod_{i<j}(1+\tau_{ij}B(p_i,p_j))$ the kernel count
\hyperref[lem:focused-kernel-count]{[7, Lemma~S2.1]} gives $\mathbb E_\nu Z_\tau
=1+O(r^22^r\eta')$. Let $I$ indicate distinct coordinates.
A collision is possible only in the same cell with equal prescribed
columns. Its probability under $\nu$ is at most $2^{g+1}/P_{\min}$.
On a collision the two vertices can be identified. The resulting
pattern is either inconsistent or contributes at most $2^{r-1}$
times a pattern on $r-1$ vertices, whose expectation is bounded by
the same kernel count. Summing over collisions and using
$\prod_i(1+\delta_i)=1+O(r2^g\vartheta)$ gives on each whole box
\[
 \mathbb E_\mu\bigl[I Z_\tau\prod_iW_i\bigr]
 =\mathbb E_\mu I+
 O\bigl(r2^g\vartheta+r^22^r\eta'+r^22^{r+g}/P_{\min}\bigr).
\]
The error is $o(1)$ uniformly by \eqref{eq:rough-cutoff}, $2^g\le L^J$,
and $P_{\min}\gg_\ell y/(r^\ell\log y)$. This is a relative estimate
against $\mathbb E_\mu I=1-O(r^2/P_{\min})$.

For the product cutoff, take the union of boxes whose upper endpoint
products are at most $Y$ and the union whose lower endpoint products
are at most $Y$. These bound the cutoff set from inside and outside.
Count ordered distinct tuples with weight $1/r!$. The outer union
minus the inner one lies in $[Y/\lambda^r,\lambda^r Y]$.
Fix the product $b'$ of the primes other than the largest. That largest
prime ranges over $[Y/(\lambda^rb'),\lambda^rY/b']$. If the interval
can contribute, its endpoints are $\gg Y^{1/(2r)}$. The prime number
theorem modulo $4$ bounds this count by
$O(r(\lambda^r-1)Y/(b'\log Y))$. Summing $1/b'$ and comparing to
the lower population bound in \hyperref[sec:supp-norm]{[7, Section~S3]} shows that
the shell is $O(r(\lambda^r-1)L^{C_0})$ times the cutoff population.
Here $C_0$ is independent of $\ell$, since the ratio of the two
harmonic sums, raised to the power $r-1$, is at most $L^{C_0}$.
Choose $\ell>C_0+3$.

On each box $I Z_\tau\prod_iW_i$ is $2^{gr+e}$ times the indicator
of the distinct tuples with the prescribed pattern. Positivity lets
us enclose its cutoff count between the two whole-box counts.
Both have relative error $o(1)$ against the cutoff population,
after this normalization. This gives the stated comparison.
\end{proof}

\subsection{Rows with prescribed labels in the model}

In the reference law of Theorem~\ref{thm:small-prime-comparison} the
block $K_a$ is fixed and all other signs are independent and uniform.
Conditioned on the corank, this is the model of
Section~\ref{sec:uniform} with a prescribed internal pattern on the
set $A$ of the first $g$ rows. The next lemma is contained in the
proof of Proposition~\ref{prop:quotient-character}.

\begin{lemma}[Exposed rows]
\label{lem:exposed-rows}
Let $K$ have the law of Section~\ref{sec:uniform} on $g+r$ rows,
conditioned on binary rank $s$ and on an event $\mathcal C$ of positive
probability determined by $B$ and the labels in a set $A$ of $g$ rows.
Conditionally on $B$ and on the labels in $A$, the labels of the
remaining rows, apart from one of them, are independent and uniform on
$\mathbb F_2^s$ conditioned on an event of probability larger than
$1/4$. The excluded label is the sum of all the other labels,
including those in $A$.
\end{lemma}

\subsection{The spectrum at every feasible 4-rank}

\begin{theorem}[Large prime factors, with small ones present]
\label{thm:small-prime-spectrum}
Use the cutoff and either of the two assumptions on $a$ in
Theorem~\ref{thm:small-prime-comparison}. Let $a=a_X$ be
squarefree with $g\le h$ prime factors, all at most $y$ and congruent
to $1$ modulo $4$, and let $k=k_X$ be integers such that the set of
$d\in\mathcal D^{\rm sm}(X;y,h)$ with $a(d)=a$ and
$\operatorname{rk}_4\operatorname{Cl}^+(d)=k$ is not empty. Let $d$ be
uniform in this set and put
\[
 s=g+r-1-k,\qquad N=2^s .
\]
Then the conclusions of Theorem~\ref{thm:rough-all-ranks} numbered two
to six hold for the Legendre matrix $K_b$ of the prime factors
exceeding $y$, with this $N$. In particular, if $N(s+1)=o(r)$, then
with probability tending to one exactly $N$ eigenvalues of $K_b$ lie
outside $[-1,1]$ and
\[
 \operatorname{rk}_4\operatorname{Cl}^+(d)
 =\omega(d)-1-\log_2\#\{i:|\lambda_i(K_b)|>1\}
 =\omega(d)-1-\operatorname{round}\Bigl(2\log_2\frac r{\lambda_{\max}(K_b)}\Bigr).
\]
If $N\to\infty$ and $N(s+1)=o(r)$, the bounds of
Proposition~\ref{prop:outlier-shift} hold for $\lambda_{\max}(K_b)$.
All statements are uniform in $a$, and therefore hold for $d$ uniform
in $\mathcal D^{\rm sm}(X;y,h)$ conditioned on its $4$-rank and on
$\omega(a(d))=g\le h$, subject also to $a(d)\le L^A$ in the
unconditional case.
\end{theorem}

\begin{proof}
For these discriminants the $4$-rank is the excess corank $\kappa$ of
the binary Laplacian of $K_d$. By
Theorem~\ref{thm:small-prime-comparison} the law of $(C_d,K_b)$ given
$a(d)=a$ has density $1+O(\epsilon^{\rm sm}_X)$ with respect to
independent uniform signs. By Proposition~\ref{prop:normalized-comparison}
with a pointwise density bound, the law given in addition
$\kappa(K_d)=k$ is within $o(1)$ in total variation of the reference
law conditioned on the same event; the event has positive reference
probability because the arithmetic set is not empty. The reference law
is the model on $g+r$ rows conditioned on rank $s$ and on the internal
pattern $K_a$ of the rows in $A=\{1,\ldots,g\}$, and $K_b=K_{A^c}$.
Section~\hyperref[sec:full-matrix-proof]{S6} of \cite{Companion} uses Lemma~\ref{lem:exposed-rows}
to compare the large-prime block with the quotient model. It gives
the empirical and edge limits, the count of large eigenvalues, and
the growing-outlier bounds. Uniform relabelling of the large-prime
indices preserves the spectrum. The eigenvalue count gives $s$,
and $k=\omega(d)-1-s$.
\end{proof}

\subsection{The complete Legendre matrix}

The complete matrix has the same empirical limit as $K_b$.
The small-prime rows can change both extreme eigenvalues through
the multiplicities of their labels.

\begin{theorem}[Spectrum of the complete matrix]
\label{thm:full-small-prime-spectrum}
Keep the assumptions and notation of Theorem~\ref{thm:small-prime-spectrum},
put $n=r+g$, and write $E_+(K)=\lambda_{\max}(K)$ and
$E_-(K)=-\lambda_{\min}(K)$.
\begin{enumerate}
\item At every feasible $4$-rank $k$, the empirical eigenvalue law of
 $K_d/\sqrt r$ approaches $\nu_{r/N}$ in bounded Lipschitz distance in
 probability.
\item If $s/(\log r\log\log r)\to\infty$, then
 both $E_\pm(K_d)/\sqrt n$ tend to $2$ in probability. If
 $r^{1/3}(\log r)^{3/2}=o(s)$, the two edge point processes
 centred at $\pm2\sqrt n$ and scaled by $n^{1/6}$ converge jointly
 to independent GOE edge processes.
\item Suppose $N\to\infty$ and $r/N\ge(\log N)^{-\beta}$ for fixed
 $0<\beta<1$. Partition the small-prime indices by the relation
 $i\sim j$ if $e_i+e_j\in\ker R_d$, and let $m_A(d)$ be the largest class
 size (zero if $g=0$). Then
 \[
 E_\pm(K_d)=(1+o_{\Pr}(1))\sqrt{r\max\{b_N,\ r/N+m_A(d)\}} .
 \]
 In particular, with probability tending to one, each $E_\pm(K_d)$ is
 between $(1-o(1))\sqrt{rb_N}$ and
 $(1+o(1))\sqrt{r\max\{b_N,r/N+g\}}$. If $g=o(b_N)$, then both
 extremes have the same first-order magnitudes as for $K_b$.
\item If $N(s+1)=o(r)$, then with probability tending to one there are
 exactly $N$ eigenvalues outside $[-1,1]$, all of magnitude
 $(1+o(1))n/\sqrt N$. In particular,
 \[
 k=n-1-\log_2\#\{i:|\lambda_i(K_d)|>1\}
   =n-1-\operatorname{round}\left(2\log_2\frac{n}{E_+(K_d)}\right).
 \]
 For growing $N$, Proposition~\ref{prop:outlier-shift} holds with $n$
 in place of $r$. At fixed $N$, centre the outliers at $\pm n/\sqrt N$
 and divide the shifts by $\sqrt n$. Their law is asymptotic to the
 mixture of the Gaussian compression laws of
 Theorem~\ref{thm:outlier-fluctuations}, with each form $B$ weighted by
 the number of $g$-tuples of labels producing $K_a$. The two
 collections of shifts are viewed as finite point measures, and
 the weights may depend on $a=a_X$.
\end{enumerate}
These assertions are uniform over the prescribed small-prime parts
and feasible ranks, with the indicated growth conditions on $r$ and $s$.
\end{theorem}

\begin{proof}
The density comparison in the proof of
Theorem~\ref{thm:small-prime-spectrum} holds for the full sign pattern.
The difference of $K_d$ and $0_g\oplus K_b$ has rank at most $2g$.
The rank inequality for empirical distribution functions gives the
first assertion since $g=O(\log r)$. To pass to bounded Lipschitz
distance, truncate using the bounded second moments of the two
empirical laws. The extra mass at zero of $0_g\oplus K_b$ is $g/n$.

For the remaining assertions, use Lemma~\ref{lem:exposed-rows}.
In the sparse range, the exposed labels are linearly independent
with probability tending to one, uniformly in the prescribed
pattern. Products of signs involving unexposed rows then have the
same comparison with independent signs as in the proof for $K_b$.
The Wigner matrix in this comparison has the prescribed block on
the first $g$ rows. Section~\hyperref[sec:full-matrix-proof]{S6} of \cite{Companion} proves the
comparison and verifies the two edge limits for this reference.

In the range of item 3 the equivalence classes are precisely the
sets of equal labels by \eqref{eq:quotient-occupancy} and the argument
following it. The $r$ independent draws have maximum occupancy
asymptotic to $b_N$. On the at most $g$ labels that appear
among the small primes, their occupancies are $r/N+o_{\Pr}(b_N)$
uniformly. Adding the exposed rows thus gives maximum occupancy
asymptotic to $\max\{b_N,r/N+m_A(d)\}$. Section~\hyperref[sec:full-matrix-proof]{S6} of \cite{Companion}
checks how the calculation of the two extremes changes when the
extra rows concentrate on these labels.

In the dense range $gN=o(r)$: if $s\le\frac12\log_2r$, use
$N\le\sqrt r$, and otherwise use $g=O(s+1)$. The relative
occupancy deviations, now centred at $n/N$, are $o_{\Pr}(1)$.
Equation~\eqref{eq:quotient-occupancy} and Weyl's inequality give
exactly $N$ outliers and the stated recovery formula. To compare
shifts, couple the full sample with $r$ independent labels by
replacing one draw with the required sum and adding the exposed
rows. The quotient matrices differ in norm by
$O_{\Pr}((g+1)\sqrt N)$, since their occupancies are comparable to
$r/N$ in every class. For growing $N$ this is
$o(\sqrt{r\log N})$ by the same split on $s$. At fixed $N$ its order
is $o(\sqrt r)$, and the multinomial central limit theorem gives the
Gaussian compression laws for each $B$. Before conditioning on
span, each exposed label tuple has the same probability. The
remaining labels fail to span with probability at most $N2^{-r+1}$
uniformly in the exposed tuple, so the mixture weights are as stated.
\end{proof}

\begin{example}[Small primes can change the extreme-eigenvalue scale]
\label{ex:core-changes-edge}
Take $r=\lfloor L/2\rfloor$, $s=\lfloor\log_2r\rfloor$ and $g=3s$,
allowed with $J=4$. Prescribe the small-prime pattern in three groups
of size $s$. In the binary encoding the cross block between the first
two groups is $I_s$, and all off-diagonal entries touching the third
group are zero. Complete the pattern by taking the Gram signs for
$B=I_s$, with two copies of the standard basis and $s$ zero labels.
In every rank-$s$ realization the first two groups are bases, by
their cross block. All labels of the third group must therefore be
zero. Each nonzero label has multiplicity at most two, so $m_A=s$
for large $s$. Here $r/N\in[1,2)$ and
$b_N\sim\log r/\log\log r$. The extreme magnitudes of the complete
matrix are asymptotic to $\sqrt{rs}$, whereas for the large-prime
submatrix they are asymptotic to $\sqrt{rb_N}$.

For an arithmetic realization, take $y=(\log X)^{64}$.
Under $\mathrm{GRH}_2$ one can choose the $g$ primes successively in
$(y/2,y]$, congruent to $1$ modulo $4$ and satisfying the prescribed
symbols with earlier primes. The prime number theorem modulo $4$
gives the principal term, and expansion of the further restrictions
into real characters gives \eqref{eq:grh-prime-sum} for their contribution.
The relative error at each step is $O(2^g y^{-1/2}(g+1)^2\log^3y)=o(1)$, so there are
enough primes to avoid repetitions. Reordering these primes by size
preserves the pattern up to permutation. The prescribed pattern
extends to binary rank $s$ by assigning zero labels to all large-prime
rows: the two bases in this realization have sum zero together.
There are $r$ distinct primes congruent to $1$ modulo $4$ in $(y,y^2]$
for large $X$, and their product with $a$ is at most $y^{g+2r}<X$.
The relative comparison in Theorem~\ref{thm:small-prime-comparison}
therefore gives a positive count for the prescribed rank stratum.
\end{example}

\begin{corollary}[Threshold for recovery by counting eigenvalues]
\label{cor:full-count-threshold}
Let $d$ be sampled as in Theorem~\ref{thm:full-small-prime-spectrum},
or unconditionally from the rough family of
Theorem~\ref{thm:rough-all-ranks} at a prescribed $4$-rank, with $g=0$
and $n=r$. Suppose $N\to\infty$ and let $M_d$ be the number of
eigenvalues of $K_d$ outside $[-1,1]$, counted with multiplicity. Then
\[
 \Pr(M_d=N)\longrightarrow
 \begin{cases}
  1,&r/N-\log N\to+\infty,\\
  \exp(-e^{-c}),&r/N-\log N\to c\in\mathbb R,\\
  0,&r/N-\log N\to-\infty .
 \end{cases}
\]
Whenever $M_d=N$, the identity $N=2^{n-1-k}$ gives the recovery formula
\[
 \operatorname{rk}_4\operatorname{Cl}^+(d)=n-1-\log_2 M_d .
\]
The limits are uniform over the admissible small-prime parts.
In particular, for each prescribed $a\le L^A$ this conclusion is
unconditional, including for every fixed product $a$ of primes
$1$ modulo $4$.
\end{corollary}

\begin{proof}
The relative comparison transfers the event $M_d=N$ from the
rank-$s$ quotient model with the prescribed small-prime block, as in the
proof of Theorem~\ref{thm:small-prime-spectrum}. When all prime factors
exceed $y$, Theorem~\ref{thm:relative-pattern} gives the transfer
unconditionally, with no exposed rows.

If a label is missing, the rank of $K+\Delta$ in
\eqref{eq:quotient-occupancy} is less than $N$. Its perturbation by
$-\Delta$ therefore has fewer than $N$ eigenvalues outside $[-1,1]$.
If every label occurs, the least singular value of the quotient matrix
$\sqrt N D^{1/2}UD^{1/2}$ is at least $\sqrt N$, so Weyl's inequality
gives exactly $N$ such eigenvalues for $N>4$.

The count cannot succeed for $N>n$. Otherwise $N\le n$ and
the first $r-1$ free labels span with probability $1-o(1)$, uniformly
in the exposed labels. Above the threshold a union bound shows that
these draws already occupy all labels. Below it we have
$N\ge r/\log r$ for large $X$ when $N\le n$, so $g=o(N)$.
The number of empty labels outside the exposed set has mean
$(N-|S|)(1-1/N)^{r-1}\to\infty$, where $S$ is the set of
exposed labels and $|S|\le g$.
The emptiness indicators have nonpositive pairwise covariances,
so with probability tending to one at least two labels remain empty.
The final label can fill at most one.

At the threshold the number of empty labels after the independent
draws converges to a Poisson variable of mean $e^{-c}$: its $j$th
factorial moment is $(N)_j(1-j/N)^{r-1}\to e^{-jc}$ for each fixed $j$.
The $g=O(\log N)$ exposed labels cover an empty label with probability
at most $g(1-1/N)^{r-1}=o(1)$. Given that a label $x$ is empty, each
free draw is uniform on $\mathbb F_2^s\setminus\{x\}$. Every nontrivial
character has mean of absolute value $1/(N-1)$ for that law. Fourier
inversion bounds the conditional probability that the final sum label
equals $x$ by $N^{-1}+(N-1)^{-(r-1)}$, regardless of the exposed labels.
Summing over empty labels shows that the final label fills one
with probability $o(1)$. The probability that the Poisson limit is
zero is $\exp(-e^{-c})$.
\end{proof}

The largest-eigenvalue rounding rule has a different range.
At the threshold with $g=0$, Theorem~\ref{thm:rough-all-ranks},
item~5, gives $2\log_2(n/E_+(K_d))-s\to-\log_2 e$ in probability
since $b_N/(r/N)\to e$.
Rounding then gives $s-1$.

\section{Recovering the four-rank from the fourth trace}
\label{sec:trace}

What information survives when there are more labels than rows?
A pair of independent labels agrees with probability $1/N$. With
$m$ rows there are $\binom m2$ chances to see such a pair. This
suggests a change in behaviour when $m^2/N$ is of order one.
The labels themselves are hidden. We will show how the eigenvalues
measure these coincidences, and how much noise the measurement adds.

Here $n$ again denotes the total number of prime factors. We allow
two observations, either all eigenvalues or just those of the
submatrix on the $r$ large primes. In the latter case we also need
to know $n$.

For a symmetric sign matrix $H$ of size $m\ge4$ with zero diagonal put
\[
 (m)_4=m(m-1)(m-2)(m-3),\qquad
 F_m=\operatorname{tr}(H^4)-m(m-1)(2m-3),\qquad
 \widehat p_m=\frac{F_m}{(m)_4}.
\]
The trace is the sum of the fourth powers of the eigenvalues.
When $\widehat p_m>0$ report
\begin{equation}\label{eq:trace-rule}
 \widehat k=n-1+\operatorname{round}(\log_2\widehat p_m).
\end{equation}
Otherwise report no estimate, which counts as a failure. Half-integer
ties are impossible for positive rational $\widehat p_m$. The input
$n$ always counts \emph{all} prime factors, even for a submatrix.

\begin{theorem}[Recovery and fluctuations]\label{thm:trace}
Sample $d=ab$ as in Theorem~\ref{thm:small-prime-spectrum}, at any
feasible prescribed narrow $4$-rank $k$. Write $n=r+g$,
$N=2^{n-1-k}$ and $p=1/N$. Use either
\begin{itemize}
\item $H=K_b$, $m=r$, throughout that theorem's range, or
\item $H=K_d$, $m=n$, if $g^4 2^g=o(r^2)$.
\end{itemize}
For the complete matrix the extra condition holds automatically
in the unconditional range $a\le(\log\log X)^A$ for fixed $A$.
The rule \eqref{eq:trace-rule} recovers $k$ with probability
tending to one as $X\to\infty$ if and only if $N=o(m^2)$.
The following bounds and limits describe the transition.
\begin{enumerate}
\item \emph{Error bound.} Let $N\le r^2$ and fix an integer $q\ge1$.
For $H=K_b$, and
also for $H=K_d$ if $g^{4q}2^g\le r^2$, we have
\begin{equation}\label{eq:high-trace}
 \mathbb E |N\widehat p_m-1|^{2q}\ll_q (N/r^2)^q .
\end{equation}
For $a\le(\log\log X)^A$ the condition holds eventually for every
fixed $q$.
\item \emph{Many equal pairs.} For either choice, if $N\to\infty$ and
$N=o(m^2)$, then
\[
 \frac{F_m-(m)_4p}{\sqrt{8}\,m^3\sqrt p}\ \Longrightarrow\ G ,
 \qquad G\sim\mathcal N(0,1).
\]
\item \emph{The boundary and beyond.} For either choice, if $m^2/N\to\lambda\in[0,\infty)$, then
\begin{equation}\label{eq:trace-law}
 \frac{F_m}{m^2}\ \Longrightarrow\
 T_\lambda=\sqrt{8}\,G+4P-\lambda,\qquad
 P\sim\operatorname{Poisson}(\lambda/2),\quad P\ \text{independent of }G .
\end{equation}
The limiting success probability is
$\Pr(\lambda/\sqrt{2}<T_\lambda<\sqrt{2}\lambda)$, zero at $\lambda=0$.
\end{enumerate}
\end{theorem}

\begin{corollary}[A range beyond counting]\label{cor:trace-example}
Take $a=1$, $|r-L/2|\le L^{2/3}$, $y=(\log X)^{64}$ and
$k=r-1-\lfloor(3/2)\log_2 r\rfloor$. Among these radicands of
prescribed rank, the fourth trace recovers $k$ with probability
$1-O_D(r^{-D})$ for every fixed $D>0$. Counting eigenvalues cannot
return $N$ for large $r$.
\end{corollary}
\begin{proof}
The rank occurs in the quotient model by
Lemma~\ref{lem:quotient-representation}, hence also in the arithmetic
family for large $X$ by Theorem~\ref{thm:small-prime-comparison}.
Here $N\asymp r^{3/2}>r$. A failure requires
$|N\widehat p_r-1|\ge 1-1/\sqrt2$. Apply \eqref{eq:high-trace} with $q\ge2D$.
\end{proof}

\begin{example}[The eight primes from the introduction]\label{ex:trace-primes}
Take $d=29\cdot37\cdot53\cdot173\cdot241\cdot373\cdot397\cdot421$.
Here is a way to check the fourth power sum without approximating
any eigenvalue. The diagonal entries of $K_d^2$ are all seven.
Among its 28 entries above the diagonal the absolute values
$0,2,4,6$ occur $6,14,6,2$ times, respectively. Thus
\[
 \operatorname{tr}(K_d^4)=\sum_{i,j}(K_d^2)_{ij}^2
 =8\cdot7^2+2(14\cdot2^2+6\cdot4^2+2\cdot6^2)=840.
\]
The rule gives $\widehat p_8=1/15$ and $\widehat k=3$.
Independently, row reduction of $R_d$ over $\mathbb F_2$ gives
rank four, so the actual narrow $4$-rank is $8-1-4=3$.
\end{example}

\subsection{What a cycle measures}

We first do the calculation for independent uniform labels in
$V=\mathbb F_2^s$ with a fixed nonsingular symmetric bilinear form $B$.
The entry at distinct indices $i,j$ is $(-1)^{B(v_i,v_j)}$.
The two ways to repeat opposite indices in a closed walk of length
four contribute $2m(m-1)^2-m(m-1)$, by inclusion and exclusion.
All adjacent repeats give zero. Thus $F_m$ sums over ordered quadruples
of distinct indices. With labels $x,y,z,w$ in cyclic order the product is
\[
 h(x,y,z,w)=(-1)^{B(x+z,y+w)} .
\]
Averaging over $x$ gives $\mathbf1_{\{y=w\}}$ by orthogonality.
The same calculation at each position shows that
\[
 h_0=h-\mathbf1_{\{x=z\}}-\mathbf1_{\{y=w\}}+p
\]
has mean zero in any one variable with the other three fixed.
Let $Z_m$ sum $h_0$ over the same ordered quadruples and put
$C_m=\sum_{i<j}\mathbf1_{\{v_i=v_j\}}$. Each unordered pair occurs
in opposite positions $4(m-2)(m-3)$ times. For \emph{any} labels,
\begin{equation}\label{eq:trace-split}
 F_m=(m)_4p+4(m-2)(m-3)\left(C_m-\tbinom m2p\right)+Z_m .
\end{equation}

The three terms have different roles. The first is the signal.
The second measures how far the count of equal pairs departs from
its mean. The last is the part of the signed cycle sum that remains
after accounting for those pairs. We first calculate the sizes of
these two sources of error.

\begin{lemma}[Independent labels]\label{lem:trace-var}
For independent uniform labels, $\mathbb EF_m=(m)_4p$ and
\[
 \operatorname{Var} F_m
 =16(m-2)^2(m-3)^2\binom m2p(1-p)+8(m)_4(1-p^2).
\]
\end{lemma}
\begin{proof}
Distinct pair indicators are pairwise independent. Every term in
$Z_m$ is orthogonal to any pair indicator and to cycles on other
four-element sets, by averaging a variable used just once. On one
set there are three unoriented cycles, each counted eight times.
For one cycle the variance of $h_0$ is
$1-p^2-2p(1-p)=(1-p)^2$. For two distinct cycles the product of
their signs is the sign of the third cycle. Their opposite pairs
are distinct, so their $h_0$ covariance is $p-p^2$. This gives
$\mathbb E Z_m^2=64\binom m4[3(1-p)^2+6(p-p^2)]$ and proves the claim.
\end{proof}

\paragraph{A finite sample check.}
In this independent model with $m\ge4$, divide the variance by
$((m)_4p)^2$ to get
\[
 \mathbb E(N\widehat p_m-1)^2
 =\frac{8(N-1)}{m(m-1)}+\frac{8(N^2-1)}{(m)_4}.
\]
Dividing once more by $(1-1/\sqrt2)^2$ bounds the probability
of a wrong answer, including a nonpositive estimate. When $N>1$
the ratio of the second term to the first is
$(N+1)/((m-2)(m-3))$. This shows why both terms matter near the
transition. The formula precedes any rank conditioning or transfer
to arithmetic samples.

\subsection{Many collisions and finitely many collisions}

Continue with independent labels, now on the $r$ large-prime indices.
All estimates below are uniform in $B$.

\paragraph{Many collisions.}
Suppose $N\to\infty$ and $r^2p\to\infty$. Then
\[
 \frac{C_r-\binom r2p}{\sqrt{\binom r2p(1-p)}}\Longrightarrow G .
\]
Indeed expand a fixed moment of order $q$ of the centered sum. The
$q$ pairs form a multigraph with $v$ vertices and $c$ components.
A vertex of degree one gives zero by conditioning. Otherwise $v\le q$
and $2c\le v$. The expectation for each graph is $O_q(p^{v-c})$.
To see this, expand the centered indicators. Imposing all equalities
costs $p^{v-c}$, and deleting an edge lowers the number of independent
equalities by at most one while supplying a factor $p$. After
normalization each graph type contributes at most a constant times
\[
 (\sqrt N/r)^{q-v}N^{c-v/2}.
\]
Only $v=q=2c$ survives. These are disjoint doubled edges. For even $q$
each pairing of the $q$ positions gives asymptotically
$\binom r2^{q/2}$ assignments of disjoint pairs, each of expectation
$[p(1-p)]^{q/2}$. Thus the limiting moments are Gaussian. By
Lemma~\ref{lem:trace-var} the residual $Z_r$ has standard deviation
$O(r^2)$ and vanishes on the scale $r^3\sqrt p$.

\paragraph{Finitely many collisions.}
When only a bounded number of collisions is expected, a single
collision changes $F_r$ by about $4r^2$ in \eqref{eq:trace-split}.
That is also the scale of the standard deviation of $Z_r$. We must
therefore keep both terms and determine their joint distribution.
Now let $r^2p\to\lambda<\infty$. We prove the joint limit
\begin{equation}\label{eq:joint-trace}
 (C_r,Z_r/r^2)\Longrightarrow(P,\sqrt8\,G)
\end{equation}
with independence. In the factorial moment of $C_r$ of order $q$,
all $q$ edges are distinct. A graph as above contributes
$O_q(r^v p^{v-c})=O_q(r^{2c-v})$. Only disjoint edges survive, giving
$(r)_{2q}p^q/2^q\to(\lambda/2)^q$, where $(r)_j$ denotes a falling
factorial.

For the $\ell$th moment of $Z_r/r^2$, every index must occur at
least twice or averaging gives zero. Terms with fewer than $2\ell$
indices cost $O_\ell(1/r)$ in total. If there are exactly $2\ell$,
each index occurs twice. In these terms replacing every $h_0$ by $h$
costs $O_\ell(p)$ in expectation per product, since the kernels are
bounded and $\mathbb E|h_0-h|\le3p$. Cancel edges occurring an even
number of times. If an edge remains, average at one incident vertex.
The sum of its remaining neighbours' labels is uniform and must be
zero for a nonzero average. Hence the expectation has magnitude at
most $p$.

If all edges cancel, the two cycles through any vertex have identical
neighbours there. Following the edges around the cycle forces both
cycles to coincide, since each next vertex also occurs only twice.
Thus the cycles occur in disjoint identical pairs up to rotation and
reversal. Each pairing contributes $8^{\ell/2}$ in the limit for even
$\ell$, from $(r)_{2\ell}$ choices of the ordered first cycles and
eight choices per partner. Odd moments vanish.

Finally fix the edges of a factorial moment and condition on all labels
at their endpoints, subject to their equalities. In the cycle moment,
terms using $j>0$ slots from these at most $2q$ indices have at most
$\lfloor(4\ell-j)/2\rfloor$ other indices unless their expectation
vanishes. After division by $r^{2\ell}$ their total is $O_{q,\ell}(1/r)$,
uniformly in the fixed labels. The remaining cycles give the same
Gaussian moments on $r-O_q(1)$ indices. Multiplying by the edge
probabilities and summing proves factorization of all mixed moments.
The product law is determined by its moments, proving
\eqref{eq:joint-trace}. In \eqref{eq:trace-split} the deterministic
terms divided by $r^2$ tend to $\lambda-2\lambda=-\lambda$.

\paragraph{Uniform bounds on higher moments.}
Let $r^2p\ge1$, now allowing bounded $N$. In the centered collision
moment of order $2q$, a graph without leaves has $v\le2q$ and
$c\le v/2$. Its contribution is
\[
 O_q(r^v p^{v-c})=O_q((r^2p)^q)
\]
because $r^v p^{v-c}=(r^2p)^{v/2}p^{v/2-c}$. In the $2q$th
moment of $Z_r$ at most $4q$ indices occur, giving $O_q(r^{4q})$.
Thus \eqref{eq:trace-split} gives
$\mathbb E|F_r-(r)_4p|^{2q}\ll_q r^{4q}(r^2p)^q$.
Division by $((r)_4p)^{2q}$ proves \eqref{eq:high-trace} for
independent labels.

\subsection{Passing to the conditioned arithmetic family}

\begin{proof}[Proof of Theorem~\ref{thm:trace}]
Work first in the uniform sign model conditioned on the given binary
rank and the internal signs of $K_a$. Use
Lemma~\ref{lem:quotient-representation} on $n$ indices. Fix $B$ and
the $g$ small-prime labels at any feasible values. Any fixed $u<r$
large-prime labels differ in total variation from independent uniforms
by at most
\[
 \sqrt5\,2^{(u-r+1)/2}.
\]
Indeed omit a large-prime index outside the selection, so its label is
the sum of the others. The proof of
Proposition~\ref{prop:quotient-character} applies with $r-1$ independent
inputs left after exposure. For a fixed moment there are only
polynomially many products of bounded kernels, each involving boundedly
many labels. The error is exponentially small even after summation.
All normalizations above cost at most polynomial factors in their
respective regimes. Thus the preceding moment proofs apply to the
large-prime block, including \eqref{eq:high-trace}.

\paragraph{Adding the small primes.}
There are two possible effects. A cycle can visit a small prime,
and an equal pair can include one. We bound them separately.
We have $g=O(\log r)$. For $a\le L^A$, $(g+1)!\le a$ gives
$g=O_A(\log r/\log\log r)$, so $g^{4q}2^g=o(r^2)$ for fixed $q$.
Retain the fixed exposure for now. The portion of $Z_n-Z_r$ with
$j$ small-prime slots per cycle has second moment
$O(g^{2j}r^{4-j})$ for $1\le j\le4$, up to exponentially small error.
Indeed in the independent calculation two cycles must use the same
set of free indices, by one-variable averaging. This includes the
deterministic bound for $j=4$. Thus $Z_n-Z_r=o_{\Pr}(r^2)$.

Write $C_n-C_r=D+U$, with $D$ counting mixed pairs and $U$ pairs of
small primes. For $D$, the sum of the $g$ indicators at one free
index has mean $gp$ and second moment at most $g^2p$ in the independent
calculation. Consequently
\[
 \mathbb E(D-rgp)^2\le rg^2p+O(e^{-c_0r})
\]
for some $c_0>0$. To bound $U$, now average over the small-prime labels.
Fix $B$ and all small-prime labels except one, $v_i$, and consider a
collision with a specified other small-prime label $v_j$. If the other
labels span a subspace of dimension less than $s-(r-1)$, the collision
is impossible under full span. Otherwise, before imposing span, $v_i$
is uniform on the solutions to at most $g-1$ affine linear equations
from the internal signs. There is no prescribed diagonal. There are
at least $N/2^{g-1}$ solutions. Each permits full span with probability
greater than $1/4$ from the $r-1$ free inputs, by the spanning product
in Proposition~\ref{prop:quotient-character}. Hence
\[
 \mathbb E U\le\binom g2\min(1,2^{g+1}p)
 \ll g^2 2^{g/2}\sqrt p=o(r\sqrt p).
\]
Together the bounds show that
$C_n-\binom n2p=C_r-\binom r2p+o_{\Pr}(1+r\sqrt p)$.
Since $n/r\to1$, \eqref{eq:trace-split} proves both fluctuation
claims for the complete matrix. It also gives
$N\widehat p_n\to1$ in probability whenever $N=o(r^2)$, including
bounded $N$, since the centered free collision count is
$O_{\Pr}(r\sqrt p)$ and $Z_r=O_{\Pr}(r^2)$.

\paragraph{Higher moments for the complete matrix.}
Suppose $r^2p\ge1$
and $g^{4q}2^g\le r^2$. The same slot count bounds the $2q$th
moment of the portion of $Z_n$ with $j$ small-prime slots per cycle
by $O_q(g^{2qj}r^{q(4-j)})$ for $0\le j\le4$, up to exponentially
small error. This is $O_q(r^{4q})$. At one free index the centered
mixed-pair count has absolute moments of order $b\ge2$ bounded by
$g^b p$ in the independent calculation, by its variance and its
absolute bound $g$. Expanding the $2q$th moment, each free index
must occur at least twice for a nonzero independent contribution. Hence, up to the same negligible error,
\[
 \mathbb E|D-rgp|^{2q}\ll_q
 g^{2q}\sum_{i=1}^q(rp)^i\ll_q (r^2p)^q,
\]
using $(rp)^i\le(r^2p)^q/r$ and $g=O(\log r)$. Finally
$0\le U\le\binom g2$ and the collision bound above give
$\mathbb E|U-\binom g2 p|^{2q}\ll_q g^{4q}2^g p\le r^2p$.
Substitution in \eqref{eq:trace-split} proves \eqref{eq:high-trace}
for the complete model.

\paragraph{From signs to fields.}
Theorem~\ref{thm:small-prime-comparison} compares the probability of
each sign pattern with its uniform probability to relative error
$\epsilon_X^{\rm sm}$. After conditioning both laws on the same
feasible rank, expectations of any nonnegative function of the signs
are within a factor $(1+\epsilon_X^{\rm sm})/(1-\epsilon_X^{\rm sm})$
of one another. Apply this only to powers of the squared error and to events
defined by $F_m$. The auxiliary labels need not be observed.

\paragraph{Why the threshold is sharp.}
Success is equivalent to $1/\sqrt2<N\widehat p_m<\sqrt2$. In the
finite-$\lambda$ regime the endpoints for $F_m/m^2$ tend to
$\lambda/\sqrt2$ and $\sqrt2\lambda$. The limiting law has a continuous
positive density, so the success probability converges as stated and
is strictly below one. If $N$ is not $o(m^2)$, a subsequence has
$m^2/N$ converging to a finite limit. This proves necessity for
\eqref{eq:trace-rule}.
\end{proof}

The threshold concerns this fourth-trace rule. It gives no upper
bound on what other functions of the spectrum might recover. In
particular, fixed $k$ gives exponentially large $N$ and lies far
outside the consistency range.

\section*{Acknowledgements and declarations}

No external funding was received for this work.  The author declares no
competing interests.

\section*{Declaration of generative AI and AI-assisted technologies in the writing process}
OpenAI Codex was used to develop ideas, explore and check arguments,
perform symbolic and finite computations, check references, and draft
and revise the text. Anthropic Claude assisted with project-internal proof reviews of earlier material. The author is responsible for all mathematical and
bibliographic claims. Finite computations do not prove the asymptotic statements.

\clearpage
\section*{Supplementary proofs}

We give the uniform relative comparison for complete Legendre-sign
patterns when the number of rough prime factors is of order
$\log\log X$. The proof keeps the product cutoff and removes repeated
prime coordinates before conditioning on the rank. We also give the
proofs of the joint edge laws for observed blocks and for the
complete matrix with prescribed small-prime signs.

References beginning with M link to the main article.
The supplementary sections and results use the prefix S.

\setcounter{section}{0}
\setcounter{subsection}{0}
\setcounter{equation}{0}
\setcounter{theorem}{0}
\renewcommand{\thesection}{S\arabic{section}}
\renewcommand{\theHsection}{supp.\arabic{section}}
\renewcommand{\theHsubsection}{supp.\arabic{section}.\arabic{subsection}}
\renewcommand{\theHequation}{supp.\arabic{equation}}
\providecommand{\theHtheorem}{}
\renewcommand{\theHtheorem}{supp.\arabic{section}.\arabic{theorem}}
\newcommand{\mainref}[1]{\hyperref[#1]{M\ref*{#1}}}
\newcommand{\maineqref}[1]{\textup{(\mainref{#1})}}
\renewcommand{\refname}{References for the supplementary proofs}
\section{Relative comparison on a rough-prime family}
\label{sec:rough-transfer}
Put $L=\log\log X$ and $e=\binom r2$. Fix $0<c<C$ and $B>1$ and let
$cL\le r\le CL$ be an integer. All logarithms are natural. Set
$Y_r=31L+12r\log2$ and assume
\begin{equation}
 \log y\le L^B,\qquad
 \frac{\log y-Y_r}{\log L}\longrightarrow\infty.
 \label{eq:focused-cutoff}
\end{equation}
Let $\mathcal D^{\rm rough}(X;y)$ be the squarefree $d\le X$ with
exactly $r$ prime factors, all exceeding $y$ and congruent to one
modulo four, and write $a_X=|\mathcal D^{\rm rough}(X;y)|$. The parameters of this set
include $r$. The window $|r-L/2|\le L^{2/3}$ is admissible, and
$y=(\log X)^{64}$ satisfies the cutoff in that window. Even for
typical $r$, every prime factor is required to exceed $y$.
Choose $d$ uniformly and label its prime factors by an independent
uniform permutation. Let $\widetilde\mu_{X,y}$ be the resulting law
of its zero-diagonal sign matrix $K_d$, and let $U_r$ be the law of
the zero-diagonal Rademacher Wigner matrix. For a sign matrix $K$,
write $\kappa(K)$ for the excess corank of its binary graph Laplacian.
It equals the narrow $4$-rank for these discriminants.

For fixed $\ell\ge1$, set $\lambda=1+r^{-\ell}$ and mark each labelled
prime by $J_i$ when $p_i\in(y\lambda^{J_i},y\lambda^{J_i+1}]$.
Write $\mathsf P=\mathcal L(\mathbf J,K_d)$ and
$\rho=\mathcal L(\mathbf J)$; the output marks need not be sorted.

\begin{theorem}[Relative pattern comparison]
\label{thm:rough-law}
Uniformly for $cL\le r\le CL$ and $Y_r\le\log y\le L^B$,
\begin{align}
 \Delta_{X,y,\ell}
 &:=\sum_{\mathbf j}\max_\tau
    |2^e\mathsf P(\mathbf j,\tau)-\rho(\mathbf j)|\notag\\
 &\ll_{\ell,B,c,C}
 \exp\{-\tfrac1{12}\log y+\tfrac{31}{12}L+r\log2+O_{\ell,B,c,C}(\log L)\}
 \notag\\
 &\quad+\exp\{-\log y+L+r\log2+O_{\ell,B,c,C}(\log L)\}+a_X^{-1}.
 \label{eq:rough-marked}
\end{align}
Under \eqref{eq:focused-cutoff}, $\Delta_{X,y,\ell}L^J\to0$ for every
fixed $J$. In particular
\begin{equation}
 \epsilon_{X,y}:=\max_\tau|2^e\widetilde\mu_{X,y}(\tau)-1|
 \le\Delta_{X,y,1}=o(1).
 \label{eq:rough-pointwise}
\end{equation}
For every graph event $C$ with $p=U_r(C)>0$,
\begin{align*}
 \widetilde\mu_{X,y}(C)&=p\{1+O(\epsilon_{X,y})\},\\
 d_{\rm TV}(\widetilde\mu_{X,y}(\cdot\mid C),U_r(\cdot\mid C))
 &\le\epsilon_{X,y}/(1-\epsilon_{X,y}),\\
 d_{\rm TV}(\mathsf P(\cdot\mid C),\rho\otimes U_r(\cdot\mid C))
 &\le\Delta_{X,y,\ell}/(1-\Delta_{X,y,\ell}).
\end{align*}
These bounds are uniform even when $p$ tends to zero arbitrarily fast.
If $r\le L$ and $y\ge(\log X)^{64}$, then
$\Delta_{X,y,\ell}\ll_{\ell,B,c,C}(\log X)^{-2}$.
If $y=\exp(L^2)$ is admissible, then
$\epsilon_{X,y}\le\exp\{-L^2/12+O_{\ell,c,C}(L)\}$.
\end{theorem}

The graph event may include both an exact corank and a prescribed
internal pattern. Uniform relabelling is part of the arithmetic law:
the theorem makes no statement about labels ordered by prime size.

\section{Counting signs on independent prime sets}

The following edge-deletion estimate \cite[proof of Theorem~4.10]{supp:KS}
is used before the norm cutoff and the distinct-prime restriction.
All operator norms below use probability measures.

\begin{lemma}[Weighted kernel count]
\label{lem:focused-kernel-count}
Let $x_1,\ldots,x_m$ be independent finite probability spaces, and let
$B_{ij}(x_i,x_j)\in\{\pm1\}$ have averaging-operator norms at most
$\eta$. For $\Phi=\prod_i\phi_i(x_i)$, $|\phi_i|\le1$, and signs
$\tau_{ij}$, put $Z_\tau=\prod_{i<j}(1+\tau_{ij}B_{ij})$. Then
\begin{align}
 |\mathbb E\Phi(Z_\tau-1)|
 &\le D_m^{(1)}:=(1+2^{m-2}\eta)^{\binom m2}-1,\label{eq:rough-weighted-atoms}\\
 \sum_{\varnothing\ne F\subseteq E(K_m)}
 \left|\mathbb E\Phi\prod_{ij\in F}B_{ij}\right|^2
 &\le D_m:=(1+2^{m-2}\eta^2)^{\binom m2}-1.\label{eq:weighted-collision}
\end{align}
For $m=1$ both bounds are zero. Complex product weights are allowed.
\end{lemma}

\begin{proof}
For a graph $H$ set $C_H=\mathbb E\prod_{ij\in H}(1+B_{ij})$.
Remove an edge $ij$ to obtain $H_0$, and remove both its endpoints to
obtain $H'$. With the other coordinates fixed, write the remaining
factors as $g f_i f_j$, where $g$ uses $H'$ and $f_i,f_j$ use edges
incident to the endpoints. They are nonnegative, with
$f_i^2=2^{d_i-1}f_i$ and $f_j^2=2^{d_j-1}f_j$.
The operator bound and Cauchy--Schwarz give
\[
 |C_H-C_{H_0}|
 \le\eta2^{(d_i+d_j-2)/2}
   \mathbb E[g\sqrt{(\mathbb E_i f_i)(\mathbb E_j f_j)}]
 \le\eta2^{m-2}\sqrt{C_{H'}C_{H_0}}.
\]
Induction and telescoping yield
$|C_H-1|\le(1+2^{m-2}\eta)^{|E(H)|}-1$.
Insert the endpoint weights before applying the operator bound, and
remove all other weights after taking absolute values. Their moduli
cannot increase the same positive counts. Telescoping now gives
\eqref{eq:rough-weighted-atoms}. Replacing $B_{ij}$ by
$\tau_{ij}B_{ij}$ changes neither its norm nor positivity of its factors.

On two independent copies $x,x'$, use the product weights
$\Phi(x)\overline{\Phi(x')}$ and the paired kernels
\[ B_{ij}(x_i,x_j)B_{ij}(x'_i,x'_j). \]
Their norms are at most $\eta^2$.
Expanding the product and subtracting the empty term
$|\mathbb E\Phi|^2$ gives exactly the sum on the left of
\eqref{eq:weighted-collision}; the first bound proves the second.
\end{proof}

\section{The norm cutoff and distinct primes}\label{sec:supp-norm}
\begin{proof}[Proof of Theorem~\ref{thm:rough-law}]
\emph{The bilinear estimate.}
We keep track of the logarithmic costs of the bilinear input. The estimate
of Friedlander--Iwaniec \cite[Lemma~2]{supp:FI}, for complex coefficients of
modulus at most one supported on odd integers, is
\[
 \left|\sum_{a\le M,b\le N}\alpha_a\beta_b(a/b)\right|
 \ll MN(M^{-1/6}+N^{-1/6})(\log(3MN))^{7/6}.
\]
On prime sets $1\bmod4$ in the $\lambda$-cells with lower endpoints at
least $y$ and upper endpoints at most $N=\exp(1)X$, fixed-progression PNT
and probability normalization give
\[
 \|T\|_{\infty\to1}\ll_\ell r^{2\ell}y^{-1/6}(\log X)^{19/6}.
\]
Since $\|T\|_{1\to\infty}\le1$, interpolation bounds the $L^2$
operator norm by its square root. On equal prime sets replace the Jacobi
diagonal zero by $B(p,p)=1$, at operator cost $1/P$ for prime count $P$.
The resulting symmetric sign kernels therefore satisfy
\begin{equation}
 \eta\ll_\ell r^\ell y^{-1/12}(\log X)^{19/12}+P_{\min}^{-1},
 \qquad P_{\min}\gg_\ell y/(r^\ell\log y).
 \label{eq:rough-operator}
\end{equation}
These estimates are uniform even for very unequal intervals.
The fixed-progression PNT error is smaller than the cell population:
$r^\ell\log z\exp(-c\sqrt{\log z})=o(1)$ uniformly for cell endpoints $z\ge y$.
It supplies a lower bound only, and is not added to the transfer error.
At $\log y\ge Y_r$ its population error is already bounded by a
polynomial in $L$ times $\exp(-c\sqrt L)$; thus this estimate is
uniform throughout the enlarged cutoff range.

For each pattern $\tau$, set
$Z_\tau=\prod_{i<j}(1+\tau_{ij}B(p_i,p_j))$.
It equals $2^e$ on that atom and zero elsewhere.
Lemma~\ref{lem:focused-kernel-count} applies with the bound
\eqref{eq:rough-operator}, including contractive complex product weights.

Put $x_*=\lfloor X\rfloor+1/2$, $\sigma=1/\log(2N)$, and
$T=N^2 2^e$. Uniformly for integer products $1\le d\le N$,
truncated Perron inversion gives
\[
 \mathbf1_{d\le X}=
 \frac1{2\pi}\int_{-T}^T
       \frac{(x_*/d)^{\sigma+it}}{\sigma+it}\,dt+O(N/T).
\]
Integration by parts proves the tail bound using
$|\log(x_*/d)|\gg N^{-1}$ and $(x_*/d)^\sigma\ll1$.
For $d=\prod_i p_i$, the phases $p_i^{-\sigma-it}$ are contractive.
Since $|Z_\tau-1|\le2^e$, \eqref{eq:rough-weighted-atoms} yields
\begin{equation}
 |\mathbb E\mathbf1_{d\le X}(Z_\tau-1)|
 \ll\log(2T/\sigma)D_r^{(1)}+N^{-1}.
 \label{eq:rough-atom-cutoff}
\end{equation}
Here $\log(2T/\sigma)=O(\log X)$. There is no factor equal to the number of graph atoms in this inversion.

\emph{Removing repeated primes.}
The incident Legendre symbols agree when two prime coordinates coincide.
We use this identity before estimating the collision contribution.
They can coincide only in the same cell. On $p_i=p_j$, the atom
vanishes unless $\tau_{ij}=1$ and $\tau_{ik}=\tau_{jk}$ for every
$k\ne i,j$, with unordered edge indices understood. In the compatible
case, delete label $j$ and denote the induced pattern by $\tau^{ij}$.
The exact identity is
\begin{equation}
 Z_\tau\big|_{p_i=p_j}=2^{r-1}Z_{\tau^{ij}}.
 \label{eq:rough-collapse}
\end{equation}
The factor is the loop factor $2$ times $r-2$ duplicate edge factors,
using $(1+u)^2=2(1+u)$ for $u=\pm1$.
Conditional on this equality, the remaining $r-1$ coordinates are still
independent and uniform on their respective prime sets. Their kernels
satisfy \eqref{eq:rough-operator}, even if more coordinates coincide.
Thus, for a common cell of size $P$,
\[
 \mathbb E\mathbf1_{p_i=p_j}Z_\tau
 \le\frac{2^{r-1}}P(1+D_{r-1}^{(1)}).
\]
Write $I_{\rm inj}$ for pairwise distinct coordinates. Positivity lets
us drop the norm cutoff in this upper bound. A union bound, also charging
the removed baseline $1$, gives
\begin{align}
 |\mathbb E I_{\rm inj}\mathbf1_{d\le X}(Z_\tau-1)|
 &\ll\log(2T/\sigma)D_r^{(1)}+N^{-1}\notag\\
 &\quad+\frac{\binom r2}{P_{\min}}
        \{2^{r-1}(1+D_{r-1}^{(1)})+1\}.
 \label{eq:rough-injective-repair}
\end{align}
Multiple coincidences are retained in the collapsed counts. The identity
uses the same Legendre kernel on incident edges and the diagonal $+1$;
it need not hold for unrelated label-dependent sign kernels.

For each nondecreasing
list of $r$ cells whose lower endpoints have product at most $X$, use
the full independent product box. If cell $j$ occurs $c_j$ times, give
each tuple weight $1/\prod_j c_j!$. A squarefree product under the
cutoff has total weight one. Every full-box product is at most
$\lambda^rX\le N$. Let $\mathcal M$ be the total full-box mass.
Before deletion a product $d=\prod_p p^{v_p}$ has weight
$1/\prod_p v_p!\le1$. Hence $\mathcal M\le F_r(N;y)$, the sum of these
weights over all such products at most $N$. Put
$H_z=\sum_{y<p\le z,\ p\equiv1(4)}p^{-1}$.
Products at most $\sqrt N$ contribute at most $\sqrt N$.
Every larger product has a coordinate exceeding $N^{1/(2r)}$.
Choose its position and use the prime-counting upper bound
$O(rN/(c\log N))$ after fixing the other product $c$; it applies since
$N/c\ge N^{1/(2r)}$. Dropping the other product restrictions gives
\[
 \mathcal M\le\sqrt N+
 O\left(\frac{rN}{\log N}\frac{H_N^{r-1}}{(r-1)!}\right).
\]
The factor $1/(r-1)!$ comes from choosing a position in an ordered
$r$-tuple of weight $1/r!$; repeats remain included.

To compare with $a_X=|\mathcal D^{\rm rough}(X;y)|$, put
$Q=X^{1/(2r)}$. Here $y<Q$ eventually, since
$\log Q=e^L/(2r)\gg L^B$. Choose $r-1$ distinct primes $q\equiv1\pmod4$ in
$(y,Q]$, and let $a$ be their product. A final prime $1\bmod4$ in
$(X/(2a),X/a]$ has $\gg X/(a\log X)$ choices. Since
$a\le X^{(r-1)/(2r)}$, this last prime exceeds $Q$ for large $X$,
so the representation is unique. Uniformly in the stated range of $y$,
\[
 H:=\sum_{y<q\le Q,\ q\equiv1(4)}q^{-1}
   \ge\tfrac12L-O_B(\log L).
\]
The repeated-index fraction in $H^{r-1}$ is at most
$\binom{r-1}2H^{-2}\sum_{q>y}q^{-2}\ll r^2/(yH^2)=o(1)$.
Dividing distinct tuples by $(r-1)!$ and using Stirling therefore gives
\begin{equation}
 a_X\gg\frac X{\log X}\frac{H^{r-1}}{(r-1)!}
 \ge X\exp\{-O_{B,c,C}(L)\},\qquad
 \frac{\mathcal M}{a_X}\ll L^{C_0}.
 \label{eq:rough-denominator}
\end{equation}
For the last bound use $H=H_Q\asymp L$, with
$H_Q\ge L/2-O_B(\log L)$, and
$H_N-H_Q=O(\log L)$, so $(H_N/H_Q)^{r-1}\le L^{O(1)}$;
the fixed exponent $C_0$ may depend on $B,c,C$, and the $\sqrt N$ term
is negligible. In fact the upper and lower bounds, with Stirling's formula,
give
\[
 \log(a_X/X)=-L+(r-1)\left(1+\log\frac{L}{2(r-1)}\right)
             +O_{B,c,C}(\log L).
\]
This controls population, with no
factor equal to the number of cells or boxes.

Retain the cell labels when summing \eqref{eq:rough-injective-repair}.
Only input-box indices are sorted; both output marks and graph are relabelled.
For each output mark the triangle inequality bounds the maximum atom discrepancy
by the sum of its box contributions. Summing over output marks charges
each box just once, since the relabelling weights sum to one. Thus
\begin{equation}
 \Delta_{X,y,\ell}\ll\frac{\mathcal M}{a_X}
 \{(\log X)D_r^{(1)}+r^22^r/P_{\min}+N^{-1}\}.
 \label{eq:rough-full-budget}
\end{equation}
This step establishes a joint estimate, not just its graph marginal.

Uniformly for $Y_r\le\log y\le L^B$,
$r^22^r\eta\le\exp\{-L+O_{\ell,B,c,C}(\log L)\}=o(1)$, so
$D_r^{(1)}\ll r^22^r\eta$.
Combining \eqref{eq:rough-operator}, \eqref{eq:rough-injective-repair}
and \eqref{eq:rough-denominator} with this assembly budget proves
\eqref{eq:rough-marked}.
The second term includes the artificial-diagonal operator cost and its
Perron factor as well as the smaller injectivity-repair cost. The
structural cutoff makes the first exponent
$-(\log y-Y_r)/12+O_{\ell,B,c,C}(\log L)$ tend to minus infinity faster
than any fixed multiple of $\log L$; the second term and $a_X^{-1}$
are smaller. This proves $\Delta_{X,y,\ell}L^J\to0$ for every
fixed $J$. If $r\le L$ and $\log y\ge64L$, the first exponent is at most
$-(11/4-\log2)L+O_{\ell,B,c,C}(\log L)$; its coefficient
$11/4-\log2=2.056852\ldots>2$. The other terms are smaller.
This gives the stated stronger rate and the special case
$y=\exp(L^2)$, also with $\Delta$ in place of $\epsilon$.

For a graph event $C$ of reference mass $p>0$, the relative density
bound gives $|\widetilde\mu_{X,y}(C)-p|\le\epsilon p$ and localized
variation at most $\epsilon p$. Normalizing as in
Proposition~\mainref{prop:normalized-comparison} gives the conditional
bound without reciprocal mass loss. For the marked assertion put
$\delta_{\mathbf j}=\max_\tau|2^e\mathsf P(\mathbf j,\tau)-\rho(\mathbf j)|$.
The unnormalized $L^1$ discrepancy on $C$ is at most
$p\sum_{\mathbf j}\delta_{\mathbf j}=p\Delta$, and its arithmetic
normalizer is at least $p(1-\Delta)$. The same normalization proves
the marked bound.
\end{proof}

\section{Blocks outside prescribed vertices}

The relative estimate and the main article's partial-observation
comparison concern different steps. The former reaches rare arithmetic
conditions; the latter determines which observed spectra retain GOE
limits after those conditions.

\begin{corollary}[Exterior block laws under internal constraints]
\label{cor:focused-exterior-goe}
In Theorem~\ref{thm:rough-law}, fix an integer-valued corank $k=k(X)$
and put $s=r-k-1$. Let $A\subseteq[r]$ be deterministic, and let
$\mathcal C$ be any event determined by the internal off-diagonal
signs on $A$, with $U_r(\kappa=k,\mathcal C)>0$.
For a fixed number of deterministic sets
$I_1,\ldots,I_b\subseteq[r]\setminus A$, suppose
$|I_i\cap I_j|\le1$ for $i\ne j$, $m_j=|I_j|\to\infty$, and
\[
 \sum_{j=1}^b m_j^{1/3}(\log m_j)^{3/2}=o(s).
\]
Conditioned on $\kappa(K_d)=k$ and $\mathcal C$, the $2b$ processes
\[
 \sum_{\xi\in\operatorname{Spec}(K_d)_{I_j,I_j}}
 \delta_{m_j^{1/6}(\pm\xi-2\sqrt{m_j})}
\]
converge jointly to independent GOE edge processes. Their largest
points converge to independent $\mathrm{TW}_1$ variables. The result
is uniform over all feasible internal conditions, including cyclic or
dense patterns, with no lower bound on their probability.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:rough-law} to the single graph event
$C=\{\kappa=k\}\cap\mathcal C$. Its conditional labelled law differs
from $U_r(\cdot\mid\kappa=k,\mathcal C)$ by at most
$\epsilon_{X,y}/(1-\epsilon_{X,y})=o(1)$.
The latter law has the asserted limits by
Theorem~\mainref{thm:fixed-edge}. Observation cannot increase total
variation, so the same limits hold arithmetically.
\end{proof}

For example, at fixed $k$, an arbitrary feasible internal pattern on
$\lfloor\gamma r\rfloor$ vertices, $0<\gamma<1$, leaves the entire
complement with GOE edge laws. This is an assertion about the complement,
not about the spectrum of the full conditioned matrix. All sets and
conditions refer to the independent uniform prime labelling above;
prime-size-selected blocks, cross-sign conditions and mark-adaptive
constraints are not covered. No extension to the main article's global
CKMP family follows from this relative estimate for a different family.

\section{Proof of the joint edge laws}
\label{sec:revised-edge-proof}

We prove Theorem~\mainref{thm:fixed-edge} of the main article.
Use its conditioned binary model and quotient labels. Here
$W_r$ is the symmetric sign matrix with independent uniform
off-diagonal signs and zero diagonal, and
$\mathfrak c(m)=m^{1/3}(\log m)^{3/2}$.

We first prove the unconditioned whole-matrix case $A=\varnothing$,
$b=1$, $I_1=[r]$, under
\begin{equation}
 \label{eq:quotient-growth}
 s_r/[r^{1/3}(\log r)^{3/2}]\longrightarrow\infty,
 \qquad s_r=r-k(r)-1.
\end{equation}
The block argument is given at the end of the proof. In the base case put
\[
 A_r=K/(2\sqrt r),\quad A_r^{\rm Wig}=W_r/(2\sqrt r),\quad
 d_r=r^{1/3}\sqrt{\log r},\quad\rho_r=r^{-2/3}\log r,\quad R_r=1+\rho_r,
\]
and write $\Xi_r^\pm=\sum_i\delta_{r^{1/6}(\pm\lambda_i(K)-2\sqrt r)}$.
Let $\Xi_{\rm GOE}^\pm$ be independent GOE edge processes.

\paragraph{Compressed traces.}
Let $S_p$ be a sum of $p$ independent uniform signs and $T_j$ the
first-kind Chebyshev polynomial, with $T_{-j}=T_j$. For fixed $t>0$
and $\epsilon\in\{0,1\}$ define
\[
 p=2\lfloor tr^{2/3}\rfloor+\epsilon,\quad m=\lceil4(t+1)d_r\rceil,
 \qquad P_{r,t,\epsilon}(x)=R_r^p\,
 \mathbb E\bigl[T_{S_p}(x/R_r)\mathbf1_{\{|S_p|\le m\}}\bigr].
\]
This has degree at most $m$ and parity $\epsilon$; the underlying
identity $x^p=\mathbb E T_{S_p}(x)$ is classical
\cite[Section~3]{supp:SV}.

\begin{lemma}[Approximation and exterior control]
\label{lem:compressed-power}
For every fixed $t>0$ and $\epsilon\in\{0,1\}$, eventually
\begin{equation}
\label{eq:compressed-uniform-error}
 \sup_{|x|\le R_r}|P_{r,t,\epsilon}(x)-x^p|\le r^{-8}.
\end{equation}
The absolute monomial coefficient sum is at most $R_r^p3^m$.
For every fixed positive integer $h$,
\begin{equation}
\label{eq:wigner-compression-lh}
 \mathbb E_{\rm Wig}\left|
 \operatorname{tr}P_{r,t,\epsilon}(A_r^{\rm Wig})
 -\operatorname{tr}(A_r^{\rm Wig})^p\right|^h\longrightarrow0.
\end{equation}
\end{lemma}

\begin{proof}
The cosine identity gives $x^p=\mathbb E T_{S_p}(x)$ on $[-1,1]$,
hence everywhere by polynomial continuation. Hoeffding's bound gives
\[
 \sup_{|x|\le R_r}|P_{r,t,\epsilon}(x)-x^p|
 \le2R_r^pe^{-m^2/(2p)},\qquad
 p\log R_r-\frac{m^2}{2p}
 =\bigl(2t-4(t+1)^2/t+o(1)\bigr)\log r<-12\log r.
\]
The recurrence $T_{j+1}=2xT_j-T_{j-1}$ gives coefficient sum at most
$3^j$, proving the remaining coefficient assertion.

For $|x|=R_r\cosh u$, $u\ge0$, we have
$|P_{r,t,\epsilon}(x)|\le R_r^pe^{mu}$. If $L$ is even and
$m/L\le1/2$, maximizing at $u=\operatorname{arctanh}(m/L)$ and using
$\operatorname{arctanh}v\le2v$ give
\[
 \sup_{u\ge0}(mu-L\log\cosh u)\le m^2/L,\qquad
 |P_{r,t,\epsilon}(x)|\le
 e^{-(L-p)\log R_r+m^2/L}|x|^L\quad(|x|\ge R_r).
\]
Take $L=2\lfloor8(t+1)^2r^{2/3}\rfloor$. The exponent divided by
$\log r$ tends to $-16t^2-30t-15<-8$; $|x|^p$ satisfies the same
bound without $m^2/L$. Hence for every real symmetric $A$,
\[
 |\operatorname{tr}P_{r,t,\epsilon}(A)-\operatorname{tr}A^p|
 \le r^{-7}+2r^{-8}\operatorname{tr}A^L.
\]
Soshnikov's mixed high-trace bounds \cite[Theorem~3]{supp:Soshnikov}
bound every fixed moment of the last trace for $A=A_r^{\rm Wig}$,
proving \eqref{eq:wigner-compression-lh}.
\end{proof}

\begin{proposition}[Compressed trace comparison]
\label{prop:compressed-trace-comparison}
Under \eqref{eq:quotient-growth}, for fixed $\ell$, $t_a>0$ and
$\epsilon_a\in\{0,1\}$,
\begin{align*}
 &\mathbb E\!\left[\prod_{a=1}^{\ell}
 \operatorname{tr}P_{r,t_a,\epsilon_a}(A_r)\;\middle|\;\kappa(R)=k(r)\right]\\
 &\quad-\mathbb E_{\rm Wig}\!\left[\prod_{a=1}^{\ell}
 \operatorname{tr}(A_r^{\rm Wig})^{2\lfloor t_a r^{2/3}\rfloor+\epsilon_a}
 \right]\longrightarrow0.
\end{align*}
Each compressed trace has bounded moments of every fixed even order.
\end{proposition}

\begin{proof}
Put $M=\sum_a\lceil4(t_a+1)d_r\rceil$. The product is an edge-sign
polynomial of degree at most $M$, with absolute coefficient sum
\[
 r^\ell R_r^{\sum_ap_a}(3\sqrt r)^M=\exp\{O(d_r\log r)\}.
\]
The odd-multiplicity edges of its closed walks form Eulerian graphs,
so each nonconstant monomial uses at most $M<r$ vertices. Its bias is
at most $11\,2^{M-s_r}$ by Proposition~\mainref{prop:quotient-character}
(use the global spanning bound for $s_r\le(r-1)/2$, the local bound
otherwise). The expectation error is thus
$\exp\{-s_r\log2+O(d_r\log r)\}=o(1)$.
Lemma~\ref{lem:compressed-power}, H\"older and the Wigner mixed-trace
bounds replace the Wigner polynomials by powers. Repeating with a fixed
even number of copies proves the moment bounds; absolute odd-power
moments are bounded by even powers at $t/2$ and $2t$.
\end{proof}

\begin{lemma}[Spectral confinement]
\label{lem:coarse-confinement}
\label{cor:edge-truncation}
Under \eqref{eq:quotient-growth}, for every fixed $B>0$,
$\Pr(\|A_r\|>R_r\mid\kappa(R)=k(r))\le C_Br^{-B}$.
Outside this event both rescaled edges have no points above
$w_r=2\log r$.
\end{lemma}

\begin{proof}
For fixed $D>0$ put $R_{0,r}=1+\rho_r/2$,
$d=\lceil Dd_r\rceil$ and $Q_r(x)=T_d(x/R_{0,r})^2$.
This is nonnegative everywhere and at most one on $[-R_{0,r},R_{0,r}]$.
The preceding exterior argument, with $2d$ in place of $m$, gives
\[
 Q_r(x)\le e^{-L\log R_{0,r}+4d^2/L}|x|^L\qquad(|x|\ge R_{0,r}).
\]
For $L=2\lfloor u_Dr^{2/3}\rfloor$, $u_D=4(D+1)^2$, the exponent
is $(-u_D+2D^2/u_D+o(1))\log r$, with coefficient below $-7/2$.
The Wigner even-trace bound gives
$\mathbb E_{\rm Wig}\operatorname{tr}Q_r(A_r^{\rm Wig})\le r+O(r^{-2})$.
Its degree is $2d=O(d_r)$ and its edge-sign coefficient sum is at most
$r(3\sqrt r)^{2d}$, so the same character comparison gives
$\mathbb E\operatorname{tr}Q_r(A_r)\le r+o(1)$.
For $|x|\ge R_r$,
\[
 Q_r(x)\ge\tfrac14e^{2d\operatorname{arcosh}(R_r/R_{0,r})}
 =\tfrac14r^{2D+o(1)},
\]
since $\operatorname{arcosh}(R_r/R_{0,r})\sim\sqrt{\rho_r}$.
Positivity and Markov give $O(r^{1-2D+o(1)})$; choose $D>B+2$.
The edge cutoff follows from $2r^{2/3}(R_r-1)=2\log r$.
\end{proof}

All times, moment orders and confidence exponents are fixed before
$r\to\infty$; \eqref{eq:quotient-growth} pays every fixed multiple
of the compressed degree.

\paragraph{Recovering the edge processes.}

Retain in $\Xi_r^+$ the points at most $w_r$ that come from positive
eigenvalues, and call the result $\widetilde\Xi_r^+$. Define
$\widetilde\Xi_r^-$ analogously from negative eigenvalues, with the
same inclusive cutoff. These
measures agree with $\Xi_r^\pm$ on every fixed compact set eventually.

\begin{lemma}[Local factorial-Laplace transfer]
\label{lem:local-laplace}
The joint factorial moment measures of
$(\widetilde\Xi_r^+,\widetilde\Xi_r^-)$ converge vaguely in every
fixed order to those of $(\Xi_{\rm GOE}^+,\Xi_{\rm GOE}^-)$. They
identify the joint point-process limit.
\end{lemma}

\begin{proof}
\emph{Trace replacement.} Fix $t>0$, let $m(u)=\lfloor ur^{2/3}\rfloor$,
$E_r=\{\|A_r\|>R_r\}$ and put
\[
 L_r^\pm(t)=\int e^{tx}\,d\widetilde\Xi_r^\pm(x),\quad
 H_r^\pm(t)=\tfrac12\operatorname{tr}
       (P_{r,t,0}\pm P_{r,t,1})(A_r),\quad
 G_r^\pm(t)=\tfrac12\operatorname{tr}A_r^{2m(t)}(1\pm A_r).
\]
Set $Z_r(t)=1+\operatorname{tr}A_r^{2m(t/2)}+
\operatorname{tr}A_r^{2m(4t)}$, and obtain $\widehat Z_r(t)$ by
replacing its powers by compressed polynomials. On $E_r^c$ their
trace errors, and $H_r^\pm-G_r^\pm$, are $O(r^{-7})$.
Proposition~\ref{prop:compressed-trace-comparison} gives, for fixed $h$,
\begin{equation}
\label{eq:compressed-envelope-moments}
 \mathbb E|\widehat Z_r(t)|^{2h}=O_{h,t}(1),\qquad
 \mathbb E[Z_r(t)^{2h}\mathbf1_{E_r^c}]=O_{h,t}(1).
\end{equation}
For $|x|\le w_r$ and $y=1+x/(2r^{2/3})$, Taylor's formula gives
$y^{2m(t)}=e^{tx}\{1+O_t(r^{-2/3}(|x|+x^2))\}$.
The smaller and larger powers in $Z_r$ control the two signs of $x$;
the parity projector's error at either edge is
$O(r^{-2/3}w_r)$. In the inner region
$1/2\le y\le1-w_r/(2r^{2/3})$,
\[
 y^{2m(t)}+e^{2tr^{2/3}(y-1)}
 \le C_te^{-c_tw_r}y^{2m(t/2)}.
\]
This follows by subtracting powers and using
$2(1-y)+\log y\ge(1-y)/2$ on $[1/2,1]$.
The region $|y|<1/2$ contributes $O_t(re^{-c_tr^{2/3}})$.
Applying these bounds at both edges yields, on $E_r^c$,
\[
 |G_r^\pm(t)-L_r^\pm(t)|
 \le C_t\{r^{-2/3}(\log r)^2+r^{-c_t}\}Z_r(t)
       +C_tre^{-c_tr^{2/3}}.
\]
This tends to zero in every fixed moment by
\eqref{eq:compressed-envelope-moments}. On $E_r$, $H_r^\pm$ has
bounded $2h$th moment and $L_r^\pm(t)\le r^{1+2t}$ deterministically.
Cauchy--Schwarz and Lemma~\ref{lem:coarse-confinement} bound its
contribution by
$O_{h,t}(\Pr(E_r)^{1/2})+r^{h(1+2t)}\Pr(E_r)=o(1)$,
taking $B>h(1+2t)+1$. Thus
\begin{equation}
\label{eq:edge-linear-lp}
 L_r^\pm(t)-H_r^\pm(t)\longrightarrow0
 \quad\text{in every fixed }L^h.
\end{equation}

\emph{Factorial measures.} Fix $q$ and an open rectangle
\begin{equation}
\label{eq:local-parameter-box}
 U_q\Subset(0,\infty)^q.
\end{equation}
For one colour the distinct-index sum satisfies
\begin{equation}
\label{eq:factorial-partition}
 \sum_{i_1,\ldots,i_q\ \mathrm{distinct}}e^{\sum_jt_jx_{i_j}}
 =\sum_{\pi\in\Pi_q}\prod_{B\in\pi}
       (-1)^{|B|-1}(|B|-1)!\,
       L_r\!\left(\sum_{j\in B}t_j\right).
\end{equation}
Apply this separately to the two colours, whose underlying eigenvalue
index sets are disjoint. Equations~\eqref{eq:edge-linear-lp}--\eqref{eq:factorial-partition},
Proposition~\ref{prop:compressed-trace-comparison} and
\cite[Corollary~6]{supp:Soshnikov} give convergence of every joint factorial
Laplace transform on $U_q$ to the independent GOE transforms.
The same comparison at doubled orders bounds the required second moments.

Write $\alpha_r^{a,b}$ for the order-$(a,b)$ factorial measure, $a+b=q$.
Choose $\mathbf t^0+[-2\delta,2\delta]^q\subset U_q$ and set
$d\nu_r(\mathbf x)=e^{\langle\mathbf t^0,\mathbf x\rangle}
 d\alpha_r^{a,b}(\mathbf x)$. The convergent transforms at the cube
corners imply
\[
 \sup_r\int e^{2\delta\|\mathbf x\|_1}\,d\nu_r<\infty,
 \qquad
 e^{2\delta\|\mathbf x\|_1}
 \le\sum_{\boldsymbol\sigma\in\{\pm1\}^q}
       e^{\langle2\delta\boldsymbol\sigma,\mathbf x\rangle}.
\]
Thus these finite measures are tight, and their transform tails are
$O(e^{-\delta R})$ on $\|\mathbf x\|_1>R$ when
$\|\mathbf z\|_\infty\le\delta$. Every subsequential limit has the
prescribed transform near zero; uniqueness of the multivariate Laplace
transform identifies it with the tilted GOE factorial measure.
Untilting on compact sets proves the asserted vague convergence.

\emph{Point-process identification.} On a bounded interval $I$, let
$M_I$ bound the entries of the $2\times2$ GOE kernel
\cite[Section~IV]{supp:TWkernel}. Its Pfaffian expansion gives
\[
 0\le\rho_j(\mathbf x)\le(2j-1)!!M_I^j\le j!(2M_I)^j,
 \qquad \mathbb E(N_I)_j\le j!(2M_I|I|)^j.
\]
Hence $\mathbb E(1+u)^{N_I}<\infty$ for small $u>0$; the independent
colours also have an exponential moment for their total count. Their
joint occupation laws on finitely many bounded intervals are therefore
moment determinate.

First factorial measures give local tightness. Any subsequential limit
has no atom at a fixed endpoint: test a shrinking continuous bump there
and use the continuous GOE first-measure density. Counts on finitely
many bounded intervals consequently converge along that subsequence.
Their joint factorial moments converge, and bounds at twice each
order give uniform integrability of all count products. The limiting
counts thus have the GOE moments; determinacy identifies their joint
law and hence the two point processes. Since $w_r\to\infty$, the same
local identification holds for the untruncated measures.
\end{proof}

\begin{proof}[Proof of Theorem~\mainref{thm:fixed-edge}]
First take $b=1$ and $I_1=[r]$. Lemma~\ref{lem:local-laplace}
identifies the two processes. Moreover its
proof gives $\sup_r\mathbb E L_r^\pm(t)<\infty$ for fixed $t>0$.
Markov and Lemma~\ref{lem:coarse-confinement} therefore give
\[
 \limsup_{r\to\infty}\Pr(\Xi_r^\pm((L,\infty))>0)\ll_te^{-tL}.
\]
For fixed $a,b$ and $T>\max(a,b)$, the joint maximum distribution
at $(a,b)$ differs from the probability
\[
 \Pr\{\Xi_r^+((a,T])=0,\Xi_r^-((b,T])=0\}
\]
by at most the
probability of a point above $T$. The zero-count probability converges
by point-process convergence and the absence of GOE endpoint atoms.
The same exponential tail bound holds for the limiting processes.
Letting first $r\to\infty$, then $T\to\infty$, proves the joint
extreme-value law.
\emph{Observed blocks after a partial observation.}
Put $M=r-1-|A|$ and $S=\sum_j\mathfrak c(m_j)$.
In block $j$, repeat the compression at size $m_j$, with
$A_j=K_{I_j,I_j}/(2\sqrt{m_j})$. For fixed moment orders, the total
degree is $L=O(\sum_jm_j^{1/3}\sqrt{\log m_j})$, and the absolute
coefficient sum is $\exp\{O(S)\}$.
If $m_* =\max_jm_j$, then $M\ge m_*-1$ and
$S\le b\mathfrak c(m_*)=o(M)$. Hence $|A|+L<r$.
Proposition~\mainref{prop:quotient-character} now gives, uniformly after
$\mathcal C$, the mixed-trace error
\[
 \exp\{-s\log2+O(S)\}
 +\exp\{-\tfrac12M\log2+O(S)\}=o(1).
\]
The first term uses the stated rank condition; the second is paid
automatically by the observed sizes. Thus fixing $A$ introduces no
extra restriction on the rank and no inverse probability cost.
Constant characters agree exactly. The reference Wigner blocks are
independent because their off-diagonal edge sets are disjoint, even
when they share one vertex. The same comparison bounds all fixed
moments of the compressed statistics.

The positive detector in block $j$ gives
$\Pr(\|A_j\|>1+m_j^{-2/3}\log m_j\mid\mathcal C)\le C_Dm_j^{-D}$ for each fixed $D$;
its comparison error is smaller than any fixed power of $m_j$.
The trace replacement in Lemma~\ref{lem:local-laplace} consequently
holds in every fixed $L^p$ at each block's own size. Telescope mixed
products and apply H\"older to these individual errors and moment
bounds. This avoids charging a large block to a smaller block's
exceptional probability. The factorial-transform and count-determinacy
argument then applies with $2b$ fixed colours; its individual tail
bounds also give convergence of their largest points.
Without $\mathcal C$, the global approximations adjoin because their metric
errors tend to zero in probability, by Slutsky's theorem on subsequences
with limiting ratios.
Every estimate is uniform in $B$, proving the theorem before averaging
over the quotient form.
\end{proof}

\begin{remark}
The additional condition may inspect only $B$ and the exposed labels.
The complete matrix can have different extreme-eigenvalue scales
when many exposed labels coincide, as in
Example~\mainref{ex:core-changes-edge}. Corollary~\ref{cor:focused-exterior-goe}
uses the relative comparison to transfer the joint block law
to the rough-prime family.
\end{remark}

\section{Spectral limits with prescribed small-prime signs}
\label{sec:full-matrix-proof}

We prove the model estimates used in
Theorems~\mainref{thm:small-prime-spectrum} and
\mainref{thm:full-small-prime-spectrum}. The first $g=O(\log r)$
labels, on a set $A$, give the prescribed small-prime block. The
remaining $r$ labels give the large-prime block. Put $n=r+g$,
$N=2^s$ and $\lambda=r/N$. We use the normalization $b_N$ from
Theorem~\mainref{thm:occupancy-extremes}. All estimates are uniform
in the prescribed pattern and the nondegenerate symmetric form $B$.

\paragraph{The large-prime submatrix.}
After exposing $B$ and the labels on $A$, use
Lemma~\mainref{lem:exposed-rows} for the remaining $r$ labels.
For the sparse bulk and sparse edge locations, use the conditional
character comparison in
Proposition~\mainref{prop:quotient-character} with $M=r-1$. For $t$
traces of total walk length $J$, the additional spanning error
after normalization is at most
$2\sqrt5\, r^{J/2-t}2^{(J-r+1)/2}$. It is negligible for the fixed
walk lengths for the bulk and the logarithmic lengths in the
edge-location argument. The quadratic character bound is unchanged.
When $s>r-1$ this range gives the semicircle limit, since $r/2^s\to0$.

In the other bulk, occupancy and dense ranges one has $s=O(\log r)$.
Given the exposed labels, the probability of a failure to span among
the $r-1$ independent labels is at most $2^{s-r+1}$. Changing the
last label changes the empirical distribution by at most $2/r$
in distribution-function distance and each occupancy by at most one.
The replacement affects one row and column of the sign matrix,
so its operator cost is $O(\sqrt r)$, smaller than the occupancy
edge scale $\sqrt{rb_N}$ since $b_N\to\infty$. This gives the bulk
and occupancy conclusions.
In the dense range, every class is occupied with high probability,
and the occupancy comparison gives the count of the large eigenvalues.
For the growing-outlier estimate, the last label changes the
relative occupancy deviations by $O(N/r)$ in norm, or $O(\sqrt N)$
on the eigenvalue scale. This is $o(\sqrt{r\log N})$ in the dense
range. The block edge law follows from Theorem~\mainref{thm:fixed-edge}
with $b=1$ and $I_1=A^c$, and the other estimates hold uniformly
in the exposed labels and $B$.

\paragraph{Products of signs for the complete matrix.}
Suppose $s/(\log r\log\log r)\to\infty$. Before conditioning on span,
a tuple of independent labels on $A$ with the prescribed signs can be
chosen in at least
$\prod_{i=0}^{g-1}(2^{s-i}-2^i)$ ways. At step $i$, the $i$ linear
conditions are independent and at most $2^i$ solutions are in the
previous span. A tuple of rank $t<g$ can be chosen in at most
\[
 \binom gt 2^{ts-t(t-1)/2}2^{t(g-t)}
\]
ways, by choosing an independent subtuple and then choosing the
other labels in its span. The ratio to the lower bound is at most
$(1+o(1))\binom gt2^{-(s-2g)(g-t)}$.
Conditioning on full span costs a factor of at most four in this
ratio, since an independent exposed tuple has $s-g\le r-1$ and
extends to full span with probability greater than $1/4$.
The probability that the exposed labels are dependent is thus
$O(g2^{2g-s})=o(1)$. We may discard this event before taking moments.

Let $W^A$ be a sign Wigner matrix whose internal block on $A$ has
been set equal to the prescribed block. For a product of signs, cancel
even powers of each entry. Let $u$ be the number of unexposed
vertices still used. If $g+u<n$, before the spanning condition these
$u$ labels are independent uniforms, even if one is the sum of the
others. The change in expectation under the spanning condition is
at most $2\sqrt5\,2^{(u-r+1)/2}$, by the proof of
Proposition~\mainref{prop:quotient-character} applied to these labels.
If any edge between two unexposed vertices remains, the quadratic
part of the exponent has polar matrix of rank at least $2s$.
The cross edges add only linear terms, so the expectation has
absolute value at most $2^{-s}$. If only cross and internal edges
remain and there is a cross edge, the linear phase is nontrivial by
independence of the exposed labels. Its average is zero. A product
entirely inside $A$ agrees exactly with that for $W^A$. Thus an
arbitrary polynomial in the signs, using at most $j$ unexposed
vertices per monomial with $g+j<n$, has comparison error at most
\[
 \left(2^{-s}+2\sqrt5\,2^{(j-r+1)/2}\right)
 \sum_F|\widehat P(F)|,
\]
where $\widehat P(F)$ are the coefficients after cancelling even powers.

\paragraph{Sparse edge locations.}
Let $H=K_b/\sqrt r$ and let $C$ be the $g\times r$ cross block.
For any fixed polynomial $P$ the comparison just proved, applied to
the squared Frobenius norm, gives
\[
 \left\|r^{-1}CP(H)C^{\mathsf T}
       -r^{-1}\operatorname{tr}(P(H))I_g\right\|=o_{\Pr}(1).
\]
Indeed the scalar polynomial for the squared Frobenius norm has
coefficient sum $r^{O_P(1)}$, which the comparison error absorbs.
In the Wigner reference, condition on the outside block $H$.
The cross rows are independent sign vectors. Each centred entry of
the displayed matrix has conditional second moment at most
$2r^{-2}\operatorname{tr}(P(H)^2)$. The expected trace on the right
is $O_P(r)$ by the fixed Wigner moment bounds, and $g^2/r=o(1)$.

In particular $CC^{\mathsf T}/r=I_g+o_{\Pr}(1)$ in operator norm.
The large-prime block has semicircle law and both edges tending to
$\pm2$ after normalization. For fixed $z>2$, approximate $(z-x)^{-1}$
by a polynomial on $[-2-\varepsilon,2+\varepsilon]$ with
$0<\varepsilon<z-2$. The bound for $CC^{\mathsf T}/r$ controls the
error of this approximation after multiplication by $C$ and
$C^{\mathsf T}$. The displayed comparison shows that
$r^{-1}C(z-H)^{-1}C^{\mathsf T}$ converges in operator norm to
$I_g\int(z-x)^{-1}\,d\nu_0(x)$. This integral is at most $1$.
Since $\|K_a\|/\sqrt r\le g/\sqrt r=o(1)$, the Schur complement of
$zI-H$ in $zI-K/\sqrt r$ is positive with probability tending to
one. Apply the same argument to $-K$ for the other bound. Interlacing
with $K_b$ then gives both locations.

\paragraph{The two edge processes.}
Suppose $s/\{r^{1/3}(\log r)^{3/2}\}\to\infty$. We first compare
$W^A/\sqrt n$ with an ordinary sign Wigner matrix $V=W_n/\sqrt n$,
using the same signs outside $A$. Their difference $D_*$ is
supported on $A\times A$ and has norm at most $2g/\sqrt n$.
The local semicircle law \cite[Theorem~2.1]{supp:EYY} at imaginary part
$\eta=n^{-1/3}$ gives
\[
 \|V\|\le3,\qquad
 \max_{i,j}\sup_{|E|\le4}|(V-E-i\eta)^{-1}_{ij}|=O(1)
\]
except on a set of probability $O(\exp(- (\log n)^3))$.
To apply it, normalize the row variance to one with $\sqrt{n-1}$.
The variance matrix has eigenvalues $1$ and $-1/(n-1)$ and all
entries at most $1/(n-1)$. The bounded entry tails permit the
stated probability, by choosing $L$ a sufficiently large multiple
of $\log\log n$ in that theorem. Changing $\sqrt{n-1}$ back to
$\sqrt n$ preserves the estimates.

Let $G_A$ denote the restriction of the resolvent to $A\times A$.
It has norm $O(g)$. The restriction for $V+tD_*$ is
$(I+tG_A(D_*)_{AA})^{-1}G_A$, of norm $O(g)$ uniformly in
$0\le t\le1$, since $g^2/\sqrt n=o(1)$. For any unit eigenvector $v$
of $V+tD_*$ take $E$ to be its eigenvalue. The spectral expansion
of the imaginary part bounds $\eta^{-1}(v|_A)(v|_A)^{\mathsf T}$
by that imaginary part in positive semidefinite order. Hence
$\|v|_A\|^2\ll g\eta$.
Each ordered eigenvalue is Lipschitz in $t$. At differentiability
points its derivative is bounded by the maximum of
$|v^{\mathsf T}D_*v|$ on its eigenspace, by the min--max principle.
It follows that on this event all shifts are $O(g^2n^{-5/6})=
o(n^{-2/3})$.

For powers $p\asymp n^{2/3}$ the mean-value theorem now makes the
difference of the traces of $(V/2)^p$ and $(W^A/(2\sqrt n))^p$ tend
to zero in every fixed moment. On the good event, for $|x|\ge1/2$
the error in $x^p$ is at most $O(p d)e^{2pd}|x|^p$, where
$d=O(g^2n^{-5/6})$. The terms with $|x|<1/2$ are exponentially small.
The absolute power sums have bounded fixed moments by the Wigner
high-moment bounds in Section~S5, using adjacent even powers for odd
$p$. On the exceptional event, the law of $W^A$ is the Wigner law
conditioned on an event of probability $2^{-\binom g2}$.
Allowing that factor in a higher moment and using Cauchy--Schwarz
with the exceptional probability still gives $o(1)$.

Use the polynomials of Section~S5 with size $n$. A fixed product
of compressed traces, or one of the confinement polynomials, has
degree $j=O(n^{1/3}\sqrt{\log n})$ and coefficient sum at most
$\exp(O(j\log n))$. The sign comparison above therefore replaces
the expectation under the quotient law by that for $W^A$, with
error $o(1)$. The exterior polynomial bounds of
Lemma~\ref{lem:compressed-power} and
Lemma~\ref{lem:coarse-confinement} use upper bounds on even high
moments. These hold for $W^A$ by the preceding comparison with
$V$. The compressed mixed moments consequently have the same
limits as in Section~S5, and the same confinement bounds hold.
The transfer of factorial Laplace transforms in
Lemma~\ref{lem:local-laplace} gives the two independent GOE
processes. The probability $o(1)$ of dependent exposed labels
does not affect convergence in distribution.

\paragraph{The edges when labels repeat.}
Here $N\to\infty$ and $\lambda\ge(\log N)^{-\beta}$, with
$0<\beta<1$. First take $r$ independent free labels and add the
exposed counts $c_x$, supported on a set $S$ of at most $g$ labels.
Write $\ell$ for the largest combined count. The free maximum is
asymptotic to $b_N$ by the independent occupancy calculation in
the main article. The binomial tail bound, summed over $S$, gives
free counts there equal to
\[
 \lambda+O_{\Pr}(\sqrt{\lambda\log\log N}+\log\log N)
           =\lambda+o_{\Pr}(b_N)
 \qquad\bigl(\lambda\le(\log N)^2\bigr).
\]
Here $g=O(\log N)$ on this range, and $b_N$ is at least $\lambda$
and a constant times $\log N/\log\log N$. Thus
$\ell=(1+o_{\Pr}(1))\max\{b_N,\lambda+\max_x c_x\}$.
For $\lambda\ge(\log N)^2$, all free counts are asymptotic to
$\lambda$ uniformly, and $g=O(\log N+\log\lambda)=o(\lambda)$.

For the spectral estimate when $\lambda\le(\log N)^2$,
Poissonize the free counts as in the proof of the occupancy theorem
in the main article. If $H_0$ is the set of exceptional Poisson
counts in that proof, enlarge it to $H=H_0\cup S$.
The same size bound $|H|/N\ll(\log N)^{-8}$ holds with the
same probability. The flat entries of $U$ give
\[
 \|U_{HH}\|\le\|U_{H_0H_0}\|+
        2\sqrt{g|H_0|/N}+g/\sqrt N=O((\log N)^{-7/2}).
\]
The counts on $H^c$ have no exposed contribution and retain the
independent truncated laws of the original proof, conditionally
on $H_0$. For $\lambda\le\sqrt{\log N}$ the Bernstein estimate for
$P_HUD_{H^c}UP_H$ therefore gives $\lambda(I_H+o(1))$.
The coupling block has norm $(1+o(1))\sqrt{\lambda\ell}$.
The largest count still lies in $H$, and the diagonal block errors
are $o(\sqrt{\lambda\ell})$: the high block is bounded by
$\ell\|U_{HH}\|$ and the low block has the original truncation bound.
In particular $\ell=O(\log N+\lambda)$ on the operator event.
For $\sqrt{\log N}\le\lambda\le(\log N)^2$, replace the low counts
by $\lambda$ as in the main article. The same involution
decomposition gives both extrema asymptotic in magnitude to
$\sqrt{\lambda\ell}$, because the error
$O(\ell\|U_{HH}\|)$ is $o(\sqrt{\lambda\ell})$.
Each operator estimate fails with probability $O(N^{-3})$ before
conditioning the total free count to be $r$, so it holds with
probability tending to one after conditioning.
For $\lambda\ge(\log N)^2$, near-uniform counts give the estimate
directly by $D^{1/2}UD^{1/2}=\lambda U+o_{\Pr}(\lambda)$.

Multiplying the quotient eigenvalues by $\sqrt N$ now gives the
two extreme magnitudes $(1+o_{\Pr}(1))\sqrt{r\ell}$. Replacing one
free row by the required sum and removing the sign diagonal costs
$O(\sqrt n)$ in operator norm, below this scale since $b_N\to\infty$.
The first $r-1$ free labels fail to span with probability at most
$N2^{-r+1}=o(1)$, so conditioning on full span changes the coupled
law by $o(1)$ in total variation.

\section*{Declarations}
No external funding was received. The author declares no competing
interests.

\section*{Declaration of generative AI and AI-assisted technologies in the writing process}
OpenAI Codex assisted with ideas, checking arguments and
references, computations, and drafting. Anthropic Claude assisted with project-internal proof reviews. Computational checks do not
replace the proofs; the author takes responsibility for the article.

\end{document}